\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{tikz}
\usepackage{graphicx}
\usepackage{float}
\usepackage{caption}

\hypersetup{colorlinks=true, linkcolor=blue, citecolor=blue, urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\title{\textbf{Characterizing the Critical Line via Normalized Dirichlet Eta Terms: Concentric Circles, a Bernoulli Lemniscate, and Integer Algebraic Curves}}
\author{Ryan Hackbarth \\ \texttt{\href{mailto:hackbarthr16@hanover.edu}{hackbarthr16@hanover.edu}}}
\date{November 17, 2026}

\begin{document}

\maketitle

\begin{abstract}
We investigate the complex plane geometry of the normalized Dirichlet eta terms $t_n(s) = \frac{1}{1-2^{1-s}}\frac{(-1)^{n-1}}{n^s}$ for $s = a+bi$ ($a \neq 1$). The two-term partial sum $S_2(s) = t_1(s) + t_2(s)$ traces a M\"obius circle that is centered at the origin $(0,0)$ if and only if $\operatorname{Re}(s) = \frac{1}{2}$, where it reduces to a scaled Blaschke factor $\frac{1}{\sqrt{2}}B(z)$ of constant radius $\frac{1}{\sqrt{2}}$. Consequently, every odd-even dyadic pair $P_m(s) = t_m(s) + t_{2m}(s) = m^{-s}S_2(s)$ collapses precessing annular rosettes into concentric origin-centered circles on the critical line with radii $\mathcal{R}_m = \frac{1}{\sqrt{2m}}$. Removing all odd-even pairs leaves the multiples-of-$4$ terms $t_{4k}(s) = k^{-s}t_4(s)$: we prove unconditionally that $t_4(a+ib)$ traces a Lemniscate of Bernoulli if and only if $\operatorname{Re}(s) = \frac{1}{2}$ (with foci at $(0,0)$ and $(1,0)$), pure powers of $2$ ($4k = 2^m$) trace closed $m$-circular rational curves, and non-powers of $2$ trace precessing lemniscate rosettes, while the even-index forward differences $D_{4m}(s) = t_{4m}(s) - t_{8m}(s) = -4^{-s}P_m(s)$ likewise trace concentric origin-centered circles. Finally, we establish a pointwise velocity--modulus duality $\left|\frac{dt_4}{d\theta}\right| = \left|t_2(\frac{1}{2}+ib)\right| = \sqrt{\frac{n}{2}}\left|t_n(\frac{1}{2}+ib)\right|$ ($\theta = b\ln 2$) yielding the perimeter $\mathcal{L}(t_4) = \frac{\Gamma(1/4)^2}{2\sqrt{\pi}}$, prove that every dyadic curve $t_{2^k}(\frac{1}{2}+ib)$ ($k \ge 1$) is an irreducible degree-$2k$ algebraic curve over $\mathbb{Z}$ governed by the Chebyshev recurrence $Q_{k+1}(W) = (3W-1)Q_k(W) - 2W^2 Q_{k-1}(W)$ ($W = 2^k(x^2+y^2)$) with signed area $\frac{2-k}{2^k}\pi$---a rationality property over $\mathbb{Q}$ that uniquely singles out $\operatorname{Re}(s) = \frac{1}{2}$ among rational abscissas in $(0,1)$---and derive a master complete elliptic perimeter formula across $\{t_{2^k}\}_{k\ge 0}$ showing that $t_4$ is the unique curve whose perimeter reduces to $\Gamma(\frac{1}{4})$ while $(t_8, t_{16})$ form a unique non-circular pointwise arc-length isometric pair.
\end{abstract}

\section{Introduction and Definitions}

The Dirichlet eta function $\eta(s)$ provides the standard analytic continuation of the Riemann zeta function $\zeta(s)$ across the critical strip $0 < \operatorname{Re}(s) < 1$ via the Euler factor normalization \cite{Apostol1976,Edwards1974,Euler1749,Titchmarsh1986}:
\begin{equation}
\zeta(s) = \frac{\eta(s)}{1 - 2^{1-s}}, \quad \text{where } \eta(s) = \sum_{n=1}^\infty \frac{(-1)^{n-1}}{n^s}.
\end{equation}

To examine the curve geometry induced by this normalization in the complex plane $\mathbb{C} \cong \mathbb{R}^2$, we distribute the prefactor into each term, defining the normalized sequence:
\begin{equation}
\label{eq:tn}
t_n(s) = \frac{1}{1 - 2^{1-s}} \cdot \frac{(-1)^{n-1}}{n^s}, \quad s = a + bi \quad (a \neq 1).
\end{equation}

For any fixed real abscissa $a \neq 1$, treating $b \in \mathbb{R}$ as the curve parameter gives each term an instantaneous modulus:
\begin{equation}
\label{eq:modulus_general}
|t_n(a+bi)| = \frac{n^{-a}}{\sqrt{1 + 4^{1-a} - 2^{2-a}\cos(b \ln 2)}}.
\end{equation}
On the critical line $a = \frac{1}{2}$, this modulus breathes between a periapsis minimum $R_{n,\min} = \frac{\sqrt{2}-1}{\sqrt{n}}$ (when $\cos(b\ln 2) = -1$) and an apoapsis maximum $R_{n,\max} = \frac{\sqrt{2}+1}{\sqrt{n}}$ (when $\cos(b\ln 2) = +1$), spanning a nearly sixfold amplitude variation.

In this paper, we show that the critical line $\operatorname{Re}(s) = \frac{1}{2}$ is a locus of simultaneous geometric and arithmetic rigidity for the sequence $\{t_n(s)\}_{n=1}^\infty$. In Sections 2 and 3, we show as geometric setup that pairing odd indices with their doubles in $P_m(s) = t_m(s) + t_{2m}(s)$ eliminates prefactor breathing on $a = \frac{1}{2}$, collapsing individual annular rosettes into origin-centered circles. In Section 4, we classify the complementary multiples-of-$4$ terms $t_{4k}(s) = k^{-s}t_4(s)$, proving unconditionally that $t_4(a+ib)$ is a Lemniscate of Bernoulli if and only if $a = \frac{1}{2}$, showing how forward dyadic differences convert both pure-power curves and rosettes into origin-centered circles, and proving that the paired pure-power-of-$2$ circles telescope identically to $(+1,0)$ for all $a > 0$ ($a \neq 1$) while all off-line $a \neq \frac{1}{2}$ sensitivity is carried by the unraveling of the remaining circles into rosettes. Finally, Section 5 establishes our main algebraic and metric theorems on the pure-power-of-$2$ hierarchy $\{t_{2^k}(\frac{1}{2}+ib)\}_{k\ge 0}$: the $\Gamma(\frac{1}{4})$ perimeter law for $t_4$, an irreducible integer Chebyshev polynomial tower and phase-locked epicyclic circle-addition law whose winding numbers govern each curve's signed area, an arithmetic rationality theorem uniquely singling out $a = \frac{1}{2}$ among rational abscissas in $(0,1)$, and a unified complete elliptic perimeter formula revealing $(t_8, t_{16})$ as pointwise arc-length isometric twins.

\section{\texorpdfstring{The Base-2 Anchor: $S_2(s) = t_1(s) + t_2(s)$ and the Critical Line $a = \frac{1}{2}$}{The Base-2 Anchor: S2(s) = t1(s) + t2(s) and the Critical Line a = 1/2}}

For $n = 1$ and $n = 2$, the term frequencies $\ln 1 = 0$ and $\ln 2$ resonate with the prefactor frequency $\ln 2$. Letting $z = e^{-i b \ln 2}$ parametrize the unit circle $|z| = 1$, each individual term is a M\"obius transformation \cite{Needham1997} of $|z| = 1$:
\begin{equation}
t_1(a+bi) = \frac{1}{1 - 2^{1-a}z}, \qquad t_2(a+bi) = \frac{-2^{-a}z}{1 - 2^{1-a}z} = \frac{1}{2} - \frac{1}{2}t_1(a+bi).
\end{equation}
For any $a \neq 1$, $t_1(a+bi)$ and $t_2(a+bi)$ trace circles symmetric across the real axis with centers $C_1(a) = (h_1(a), 0)$, $C_2(a) = (h_2(a), 0)$ and radii $\mathcal{R}_1(a)$, $\mathcal{R}_2(a)$ given by:
\begin{align}
h_1(a) &= \frac{1}{1 - 4^{1-a}}, & \mathcal{R}_1(a) &= \frac{2^{1-a}}{|1 - 4^{1-a}|}, \\
h_2(a) &= \frac{-2^{1-2a}}{1 - 4^{1-a}}, & \mathcal{R}_2(a) &= \frac{2^{-a}}{|1 - 4^{1-a}|}.
\end{align}

On the critical line $a = \frac{1}{2}$, let $B(z) = \frac{\sqrt{2} - z}{1 - \sqrt{2}z}$ denote the unit-modulus Blaschke factor ($|B(z)| = 1$ for $|z| = 1$) \cite{GarciaMashreghiRoss2018,Garnett2007}. Then $t_1$ and $t_2$ admit the explicit representations:
\begin{align}
t_1\left(\frac{1}{2} + bi\right) &= -1 + \sqrt{2}\,B(z), \quad \text{centered at } C_1 = (-1, 0), \ \mathcal{R}_1 = \sqrt{2} \approx 1.4142 \text{ (Figure \ref{fig:t1})}, \\
t_2\left(\frac{1}{2} + bi\right) &= +1 - \frac{1}{\sqrt{2}}\,B(z), \quad \text{centered at } C_2 = (+1, 0), \ \mathcal{R}_2 = \frac{1}{\sqrt{2}} \approx 0.7071 \text{ (Figure \ref{fig:t2})}.
\end{align}

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=1.55]
  \draw[step=0.5, gray!30, thin] (-2.6,-1.6) grid (1.1,1.6);
  \draw[->, thick] (-2.7,0) -- (1.2,0) node[right] {$\operatorname{Re}(z)$};
  \draw[->, thick] (0,-1.7) -- (0,1.7) node[above] {$\operatorname{Im}(z)$};
  \foreach \x in {-2.5,-2.0,-1.5,-1.0,-0.5,0.5,1.0}
    \draw (\x,2pt) -- (\x,-2pt) node[below, font=\scriptsize] {$\x$};
  \foreach \y in {-1.5,-1.0,-0.5,0.5,1.0,1.5}
    \draw (2pt,\y) -- (-2pt,\y) node[left, font=\scriptsize] {$\y$};
  \draw[blue!80!black, ultra thick] (-1,0) circle ({sqrt(2)});
  \filldraw[blue!80!black] (-1,0) circle (1.6pt) node[below=4pt, font=\small\bfseries] {$C_1 = (-1,0)$};
  \filldraw[black] ({-1-sqrt(2)},0) circle (1.6pt) node[above left, font=\small] {$b=0$};
  \filldraw[black] ({-1+sqrt(2)},0) circle (1.6pt) node[above right, font=\small] {$b=\frac{\pi}{\ln 2}$};
  \draw[dashed, thick, blue!80!black] (-1,0) -- ({-1+sqrt(2)*cos(45)}, {sqrt(2)*sin(45)}) node[midway, above, sloped, font=\small\bfseries] {$\mathcal{R}_1 = \sqrt{2} \approx 1.414$};
\end{tikzpicture}
\caption{Locus of $t_1(\frac{1}{2}+bi) = \frac{1}{1 - 2^{1/2-bi}}$ in the complex plane: a circle centered at $C_1 = (-1,0)$ with radius $\mathcal{R}_1 = \sqrt{2} \approx 1.4142$.}
\label{fig:t1}
\end{figure}

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=2.0]
  \draw[step=0.5, gray!30, thin] (-0.5,-1.0) grid (2.0,1.0);
  \draw[->, thick] (-0.6,0) -- (2.1,0) node[right] {$\operatorname{Re}(z)$};
  \draw[->, thick] (0,-1.1) -- (0,1.1) node[above] {$\operatorname{Im}(z)$};
  \foreach \x in {-0.5,0.5,1.0,1.5,2.0}
    \draw (\x,1.5pt) -- (\x,-1.5pt) node[below, font=\scriptsize] {$\x$};
  \foreach \y in {-1.0,-0.5,0.5,1.0}
    \draw (1.5pt,\y) -- (-1.5pt,\y) node[left, font=\scriptsize] {$\y$};
  \draw[red!80!black, ultra thick] (1,0) circle ({1/sqrt(2)});
  \filldraw[red!80!black] (1,0) circle (1.4pt) node[below=4pt, font=\small\bfseries] {$C_2 = (+1,0)$};
  \filldraw[black] ({1+1/sqrt(2)},0) circle (1.4pt) node[above right, font=\small] {$b=0$};
  \filldraw[black] ({1-1/sqrt(2)},0) circle (1.4pt) node[above left, font=\small] {$b=\frac{\pi}{\ln 2}$};
  \draw[dashed, thick, red!80!black] (1,0) -- ({1+cos(45)/sqrt(2)}, {sin(45)/sqrt(2)}) node[midway, above, sloped, font=\small\bfseries] {$\mathcal{R}_2 = \frac{1}{\sqrt{2}} \approx 0.707$};
\end{tikzpicture}
\caption{Locus of $t_2(\frac{1}{2}+bi) = \frac{-2^{-(1/2+bi)}}{1 - 2^{1/2-bi}}$ on the critical line $a = \frac{1}{2}$: a circle centered at $C_2 = (+1,0)$ with radius $\mathcal{R}_2 = \frac{1}{\sqrt{2}} \approx 0.7071$.}
\label{fig:t2}
\end{figure}

Grouping $t_1(s)$ and $t_2(s)$ yields the two-term partial sum:
\begin{equation}
S_2(s) = t_1(s) + t_2(s) = \frac{1 - 2^{-s}}{1 - 2^{1-s}} = \frac{1}{2} + \frac{1}{2}t_1(s),
\end{equation}
which acts on $|z|=1$ as the M\"obius transformation $M_a(z) = \frac{1 - 2^{-a}z}{1 - 2^{1-a}z}$.

\begin{proposition}[Center and Radius of $S_2$]
\label{prop:S2}
For any fixed $a \in \mathbb{R} \setminus \{1\}$, the locus of $S_2(a+bi)$ is a circle centered on the real axis at $C(a) = (h(a), 0)$ with radius $\mathcal{R}(a)$, where:
\begin{equation}
h(a) = h_1(a) + h_2(a) = \frac{1 - 2^{1-2a}}{1 - 4^{1-a}}, \qquad \mathcal{R}(a) = \frac{1}{2}\mathcal{R}_1(a) = \frac{2^{-a}}{|1 - 4^{1-a}|}.
\end{equation}
In particular, $S_2(a+bi)$ is centered at the origin $(0,0)$ if and only if $a = \frac{1}{2}$, where it reduces to the scaled Blaschke factor $S_2(\frac{1}{2}+bi) = \frac{1}{\sqrt{2}}B(z) = \frac{1}{\sqrt{2}}e^{i\Phi_2(b)}$ of constant modulus $\mathcal{R}(\frac{1}{2}) = \frac{1}{\sqrt{2}}$ and angular speed $\left|\frac{d\Phi_2}{db}\right| = \frac{\ln 2}{3 - 2\sqrt{2}\cos(b\ln 2)}$.
\end{proposition}

\begin{proof}
Since $M_a(z)$ has real coefficients, its real-axis intercepts occur at $z = +1$ ($b = 0$) and $z = -1$ ($b = \frac{\pi}{\ln 2}$), namely $x_\pm(a) = \frac{1 \mp 2^{-a}}{1 \mp 2^{1-a}}$. Their midpoint and half-distance give $h(a) = \frac{x_+(a) + x_-(a)}{2} = \frac{1 - 2^{1-2a}}{1 - 4^{1-a}}$ and $\mathcal{R}(a) = \frac{|x_+(a) - x_-(a)|}{2} = \frac{2^{-a}}{|1 - 4^{1-a}|}$. Setting $h(a) = 0$ ($a \neq 1$) requires $1 - 2^{1-2a} = 0$, which holds uniquely at $a = \frac{1}{2}$ (Figure \ref{fig:sum}).
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=1.55]
  \draw[step=0.5, gray!30, thin] (-2.6,-1.6) grid (1.9,1.6);
  \draw[->, thick] (-2.7,0) -- (2.0,0) node[right] {$\operatorname{Re}(z)$};
  \draw[->, thick] (0,-1.7) -- (0,1.7) node[above] {$\operatorname{Im}(z)$};
  \foreach \x in {-2.5,-2.0,-1.5,-1.0,-0.5,0.5,1.0,1.5}
    \draw (\x,2pt) -- (\x,-2pt) node[below, font=\scriptsize] {$\x$};
  \foreach \y in {-1.5,-1.0,-0.5,0.5,1.0,1.5}
    \draw (2pt,\y) -- (-2pt,\y) node[left, font=\scriptsize] {$\y$};
  \draw[blue!75!black, dashed, very thick] (-1,0) circle ({sqrt(2)});
  \filldraw[blue!75!black] (-1,0) circle (1.5pt) node[above=3pt, font=\scriptsize\bfseries] {$C_1=(-1,0)$};
  \draw[red!80!black, dotted, very thick] (1,0) circle ({1/sqrt(2)});
  \filldraw[red!80!black] (1,0) circle (1.5pt) node[above=3pt, font=\scriptsize\bfseries] {$C_2=(+1,0)$};
  \draw[violet, ultra thick] (0,0) circle ({1/sqrt(2)});
  \filldraw[violet] (0,0) circle (1.8pt) node[below right=2pt, font=\footnotesize\bfseries] {$C=(0,0)$};
  \draw[violet, dashed, thick] (0,0) -- ({cos(45)/sqrt(2)}, {sin(45)/sqrt(2)}) node[midway, above, sloped, font=\scriptsize\bfseries] {$\mathcal{R}=\frac{1}{\sqrt{2}}$};
  \node[blue!80!black, font=\small\bfseries] at (-1.85, 1.32) {$t_1(\frac{1}{2}+bi)$};
  \node[red!80!black, font=\small\bfseries] at (1.45, 0.78) {$t_2(\frac{1}{2}+bi)$};
  \node[violet, font=\small\bfseries] at (-0.48, 0.82) {$S_2 = t_1 + t_2$};
\end{tikzpicture}
\caption{Superposition of $t_1(\frac{1}{2}+bi)$ (dashed blue, $C_1=(-1,0)$, $\mathcal{R}_1=\sqrt{2}$), $t_2(\frac{1}{2}+bi)$ (dotted red, $C_2=(+1,0)$, $\mathcal{R}_2=\frac{1}{\sqrt{2}}$), and their sum $S_2(\frac{1}{2}+bi) = t_1 + t_2$ (solid purple), which forms a circle centered at $(0,0)$ with radius $\mathcal{R} = \frac{1}{\sqrt{2}} \approx 0.7071$.}
\label{fig:sum}
\end{figure}

When $a \neq \frac{1}{2}$, the circle $S_2(a+bi)$ shifts its center $C(a) = (h(a), 0)$ off the origin along the real axis, as summarized in Table \ref{tab:shifts} and illustrated in Figure \ref{fig:offcenter}.

\begin{table}[H]
\centering
\caption{Center $C(a) = (h(a), 0)$ and radius $\mathcal{R}(a) = \frac{2^{-a}}{|1 - 4^{1-a}|}$ of $S_2(a+bi) = t_1 + t_2$ across positive values of $a = \operatorname{Re}(s)$.}
\label{tab:shifts}
\small
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Real Part $a$} & \textbf{Center $C(a) = (h(a), 0)$} & \textbf{Radius $\mathcal{R}(a)$} & \textbf{Shift Relative to $(0,0)$} \\ \midrule
$a = 0.25$ ($0 < a < \frac{1}{2}$) & $(\frac{3-\sqrt{2}}{7}, \, 0) \approx (+0.227, 0)$ & $\frac{2^{-1/4}}{2\sqrt{2}-1} \approx 0.460$ & Shifted right ($h(a) > 0$) \\
\textbf{$a = 0.50$ (Critical Line)} & \textbf{$(0, \, 0)$} & \textbf{$\frac{1}{\sqrt{2}} \approx 0.707$} & \textbf{Centered at origin $(0,0)$} \\
$a = 0.75$ ($\frac{1}{2} < a < 1$) & $(-\frac{1}{\sqrt{2}}, \, 0) \approx (-0.707, 0)$ & $\frac{2^{-3/4}}{\sqrt{2}-1} \approx 1.436$ & Shifted left ($h(a) < 0$) \\
$a = 1.50$ ($a > 1$) & $(+\frac{3}{2}, \, 0) = (+1.500, 0)$ & $\frac{1}{\sqrt{2}} \approx 0.707$ & Shifted right ($h(a) > 0$) \\ \bottomrule
\end{tabular}
\end{table}

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=1.55]
  \draw[step=0.5, gray!30, thin] (-2.3,-1.6) grid (1.1,1.6);
  \draw[->, thick] (-2.4,0) -- (1.2,0) node[right] {$\operatorname{Re}(z)$};
  \draw[->, thick] (0,-1.7) -- (0,1.7) node[above] {$\operatorname{Im}(z)$};
  \foreach \x in {-2.0,-1.5,-1.0,-0.5,0.5,1.0}
    \draw (\x,2pt) -- (\x,-2pt) node[below, font=\scriptsize] {$\x$};
  \foreach \y in {-1.5,-1.0,-0.5,0.5,1.0,1.5}
    \draw (2pt,\y) -- (-2pt,\y) node[left, font=\scriptsize] {$\y$};
  \draw[violet, ultra thick] (0,0) circle (0.7071);
  \filldraw[violet] (0,0) circle (1.8pt);
  \draw[green!60!black, dashed, very thick] (0.2265,0) circle (0.4599);
  \filldraw[green!60!black] (0.2265,0) circle (1.8pt);
  \draw[orange!90!black, dashdotted, very thick] (-0.7071,0) circle (1.4355);
  \filldraw[orange!90!black] (-0.7071,0) circle (1.8pt);
  
  \node[violet, font=\footnotesize\bfseries] at (0.48, 0.82) {$a=0.50: C=(0,0)$};
  \node[green!50!black, font=\footnotesize\bfseries] at (0.58, -0.56) {$a=0.25: C\approx(0.227,0)$};
  \node[orange!85!black, font=\footnotesize\bfseries] at (-1.15, 1.52) {$a=0.75: C=(-\frac{1}{\sqrt{2}},0)$};
\end{tikzpicture}
\caption{Off-center shift of the circle $S_2(a+bi) = t_1 + t_2$ when $a \neq \frac{1}{2}$: $a = 0.50$ is centered at $(0,0)$ (solid purple, $\mathcal{R} \approx 0.707$), $a = 0.25$ shifts right to $C = (\frac{3-\sqrt{2}}{7}, 0) \approx (+0.227, 0)$ (dashed green, $\mathcal{R} \approx 0.460$), and $a = 0.75$ shifts left to $C = (-\frac{1}{\sqrt{2}}, 0) \approx (-0.707, 0)$ (dash-dot orange, $\mathcal{R} \approx 1.436$).}
\label{fig:offcenter}
\end{figure}

\section{The Dyadic Pairing Identity}

For individual unpaired terms $t_n(s) = (-1)^{n-1}n^{-s}t_1(s)$ with $n \ge 3$ ($n \neq 2^k$), the linear independence of $\ln n$ and $\ln 2$ over $\mathbb{Q}$ causes the rotation $e^{-i b \ln n}$ to spin an off-center circle around the origin, densely filling an origin-centered annulus by Kronecker's approximation theorem, as applied to Dirichlet series phases by Bohr and Courant \cite{BohrCourant1914,HardyWright2008}. Grouping every odd integer $m \in \{1, 3, 5, \dots\}$ with its even double $2m$ factors out $m^{-s}$ and locks the prefactor to $S_2(s)$, defining the $m$-th dyadic pair:
\begin{equation}
P_m(s) = t_m(s) + t_{2m}(s) = \frac{1}{m^s} \left(\frac{1 - 2^{-s}}{1 - 2^{1-s}}\right) = \frac{1}{m^s} S_2(s).
\end{equation}

\begin{corollary}
\label{cor:dyadic}
On the critical line $a = \frac{1}{2}$, every dyadic pair $P_m\left(\frac{1}{2}+bi\right)$ ($m \ge 1$ odd) traces a circle centered at the origin $(0,0)$ with radius $\mathcal{R}_m = \frac{1}{\sqrt{2m}}$ (Figure \ref{fig:cor41}):
\begin{equation}
\left|P_m\left(\frac{1}{2} + bi\right)\right| = m^{-1/2} \left|S_2\left(\frac{1}{2} + bi\right)\right| = \frac{1}{\sqrt{2m}}.
\end{equation}
Conversely, for $a \in (0, \infty) \setminus \{\frac{1}{2}, 1\}$, $P_1(a+bi) = S_2(a+bi)$ remains an off-center circle, whereas for every odd $m \ge 3$ the closure of $\{P_m(a+bi) : b \in \mathbb{R}\}$ is an annulus bounded between $\big||h(a)| - \mathcal{R}(a)\big|m^{-a}$ and $\big(|h(a)| + \mathcal{R}(a)\big)m^{-a}$ of radial thickness
\begin{equation}
\Delta R_m(a) = 2\min\!\big(|h(a)|, \mathcal{R}(a)\big)\,m^{-a} = \begin{cases} 2|h(a)|m^{-a}, & 0 < a < 1, \\ 2\mathcal{R}(a)m^{-a}, & a > 1. \end{cases}
\end{equation}
\end{corollary}

\begin{proof}
At $a = \frac{1}{2}$, Proposition \ref{prop:S2} gives $|S_2(\frac{1}{2}+bi)| = \frac{1}{\sqrt{2}}$ for all $b \in \mathbb{R}$, yielding $\mathcal{R}_m = \frac{1}{\sqrt{2m}}$. For $a \notin \{\frac{1}{2}, 1\}$ and odd $m \ge 3$, $\frac{\ln m}{\ln 2} \notin \mathbb{Q}$, so $(e^{-ib\ln 2}, e^{-ib\ln m})$ is dense on $S^1 \times S^1$ \cite{BohrCourant1914,HardyWright2008}. Thus $|P_m(a+bi)|$ sweeps out the interval from $\big||h(a)| - \mathcal{R}(a)\big|m^{-a}$ to $(|h(a)| + \mathcal{R}(a))m^{-a}$, of width $2\min(|h(a)|, \mathcal{R}(a))m^{-a}$. Letting $y = 2^a$, $|h(a)| < \mathcal{R}(a)$ is equivalent to $|y^2 - 2| < y$, which holds for $y \in (1, 2)$ ($0 < a < 1$) and reverses for $y > 2$ ($a > 1$).
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=2.8]
  \draw[step=0.2, gray!30, thin] (-0.85,-0.85) grid (0.85,0.85);
  \draw[->, thick] (-0.9,0) -- (0.9,0) node[right] {$\operatorname{Re}(z)$};
  \draw[->, thick] (0,-0.9) -- (0,0.9) node[above] {$\operatorname{Im}(z)$};
  \foreach \x in {-0.8,-0.6,-0.4,-0.2,0.2,0.4,0.6,0.8}
    \draw (\x,1pt) -- (\x,-1pt) node[below, font=\scriptsize] {$\x$};
  \foreach \y in {-0.8,-0.6,-0.4,-0.2,0.2,0.4,0.6,0.8}
    \draw (1pt,\y) -- (-1pt,\y) node[left, font=\scriptsize] {$\y$};
  \draw[violet, ultra thick] (0,0) circle (0.7071);
  \draw[violet, dashed, thick] (0,0) -- ({0.7071*cos(45)}, {0.7071*sin(45)});
  \draw[teal!85!black, ultra thick] (0,0) circle (0.4082);
  \draw[teal!85!black, dashed, thick] (0,0) -- ({0.4082*cos(135)}, {0.4082*sin(135)});
  \draw[orange!90!black, ultra thick] (0,0) circle (0.3162);
  \draw[orange!90!black, dashed, thick] (0,0) -- ({0.3162*cos(-45)}, {0.3162*sin(-45)});
  \filldraw[black] (0,0) circle (0.9pt) node[below left=1pt, font=\scriptsize\bfseries] {$C=(0,0)$};
  
  \node[violet, font=\footnotesize\bfseries, fill=white, inner sep=1pt] at (0.52, 0.62) {$P_1 = t_1+t_2 \ (\mathcal{R}_1=\frac{1}{\sqrt{2}}\approx 0.707)$};
  \node[teal!85!black, font=\footnotesize\bfseries, fill=white, inner sep=1pt] at (-0.45, 0.45) {$P_3 = t_3+t_6 \ (\mathcal{R}_3=\frac{1}{\sqrt{6}}\approx 0.408)$};
  \node[orange!90!black, font=\footnotesize\bfseries, fill=white, inner sep=1pt] at (0.42, -0.35) {$P_5 = t_5+t_{10} \ (\mathcal{R}_5=\frac{1}{\sqrt{10}}\approx 0.316)$};
\end{tikzpicture}
\caption{Illustration of Corollary \ref{cor:dyadic} on the critical line $a = \frac{1}{2}$: the odd-even pairs $P_1 = t_1+t_2$ ($\mathcal{R}_1 = \frac{1}{\sqrt{2}} \approx 0.7071$), $P_3 = t_3+t_6$ ($\mathcal{R}_3 = \frac{1}{\sqrt{6}} \approx 0.4082$), and $P_5 = t_5+t_{10}$ ($\mathcal{R}_5 = \frac{1}{\sqrt{10}} \approx 0.3162$) trace concentric circles centered at $(0,0)$.}
\label{fig:cor41}
\end{figure}

\section{\texorpdfstring{Geometric Forms and Dyadic Pairings of the Multiples-of-4 Subseries}{Geometric Forms and Dyadic Pairings of the Multiples-of-4 Subseries}}

Removing all odd-even pairs $P_m(s) = t_m(s) + t_{2m}(s)$ ($m = 1, 3, 5, \dots$) from $\{t_n(s)\}_{n=1}^\infty$ strips out all odd indices ($n \equiv 1, 3 \pmod 4$) and all singly-even indices ($n = 2m \equiv 2 \pmod 4$). The remaining terms are strictly the multiples of $4$ ($n = 4k$, $k \in \mathbb{N}$), which factor through the anchor term $t_4(s)$ (for $\operatorname{Re}(s) > 1$ as a convergent series, and meromorphically across $\mathbb{C}$ by analytic continuation):
\begin{equation}
t_{4k}(s) = \frac{-1}{(1 - 2^{1-s})(4k)^s} = \frac{1}{k^s} t_4(s), \qquad t_4(s) = \frac{-4^{-s}}{1 - 2^{1-s}}, \qquad \sum_{k=1}^\infty t_{4k}(s) = t_4(s)\,\zeta(s).
\end{equation}

On the critical line $s = \frac{1}{2} + ib$, where $z = e^{-i b \ln 2}$ parametrizes $|z| = 1$, the individual terms $t_{4k}(\frac{1}{2} + ib)$ separate into three distinct geometric forms depending on $k \in \mathbb{N}$ (Figure \ref{fig:mult4_chat}).

\subsection{\texorpdfstring{The Three Geometric Forms of Individual Terms $t_{4k}(\frac{1}{2}+ib)$}{The Three Geometric Forms of Individual Terms t4k(1/2+ib)}}

\begin{enumerate}
    \item \textbf{The Anchor Term $t_4(\frac{1}{2} + ib)$ ($k = 1$): An Exact Lemniscate of Bernoulli (Uniquely at $a = \frac{1}{2}$).}
    Whereas $t_1(\frac{1}{2}+ib)$ and $t_2(\frac{1}{2}+ib)$ are degree-$1$ M\"obius images of $|z| = 1$, the anchor term $t_4(\frac{1}{2}+ib) = \frac{-z^2}{2(1 - \sqrt{2}z)}$ is quadratic in $z$. Using $1 - 4^{1-s} = (1 - 2^{1-s})(1 + 2^{1-s})$, $t_4(s)$ decomposes for any $s \in \mathbb{C} \setminus \{1 + \frac{2\pi i j}{\ln 2}\}$ as $t_4(s) = \frac{1}{4}(1 + 2^{1-s}) - \frac{1}{4}t_1(s)$, which on $a = \frac{1}{2}$ gives the two-arm epicyclic representation:
    \begin{equation}
    t_4\left(\frac{1}{2} + ib\right) = \frac{1}{2} + \frac{1}{2\sqrt{2}}\Big(z - B(z)\Big).
    \end{equation}
    Measuring distances from $t_4(\frac{1}{2}+ib)$ to $F_1 = (0,0)$ and $F_2 = (+1,0)$ on $|z| = 1$ ($\bar{z} = z^{-1}$) reveals an exact denominator cancellation:
    \begin{enumerate}
        \item \textbf{Distance to $F_1 = (0,0)$:} $\left|t_4\left(\frac{1}{2}+ib\right) - 0\right| = \frac{|z|^2}{2|1 - \sqrt{2}z|} = \frac{1}{2\left|1 - \sqrt{2}z\right|}$.
        \item \textbf{Distance to $F_2 = (+1,0)$:} Since $t_4(\frac{1}{2}+ib) - 1 = \frac{-z^2 + 2\sqrt{2}z - 2}{2(1-\sqrt{2}z)} = \frac{-z^2(1 - \sqrt{2}\bar{z})^2}{2(1-\sqrt{2}z)}$, its modulus is $\left|t_4\left(\frac{1}{2}+ib\right) - 1\right| = \frac{\left|1 - \sqrt{2}z\right|}{2}$.
        \item \textbf{Constant Bipolar Product (Lemniscate Law):} Multiplying the two distances eliminates $\left|1 - \sqrt{2}z\right|$ identically for all $b \in \mathbb{R}$:
        \begin{equation}
        \left|t_4\left(\frac{1}{2} + ib\right) - 0\right| \cdot \left|t_4\left(\frac{1}{2} + ib\right) - 1\right| = \frac{1}{4}.
        \end{equation}
    \end{enumerate}
    Consequently (Figure \ref{fig:mult4_chat}a), $t_4(\frac{1}{2}+ib)$ traces a Lemniscate of Bernoulli \cite{Hilton1920,Lawrence1972} with foci $F_1 = (0,0)$ and $F_2 = (+1,0)$, self-intersection node $C_4 = (+\frac{1}{2}, 0)$ (crossed at $\pm 45^\circ$ tangents when $b\ln 2 \equiv \pm \frac{\pi}{4} \pmod{2\pi}$), horizontal span $x \in [\frac{1-\sqrt{2}}{2}, \, \frac{1+\sqrt{2}}{2}]$, vertical span $y \in [-\frac{1}{4}, +\frac{1}{4}]$, and centered polar/Cartesian equations ($u = x - \frac{1}{2} = \rho\cos\alpha$, $y = \rho\sin\alpha$):
    \begin{equation}
    2\left(\left(x - \frac{1}{2}\right)^2 + y^2\right)^2 = \left(x - \frac{1}{2}\right)^2 - y^2 \quad \Longleftrightarrow \quad \rho^2 = \frac{1}{2}\cos(2\alpha).
    \end{equation}
    Moreover, this lemniscate geometry holds \emph{unconditionally} only at $a = \frac{1}{2}$ (even allowing arbitrary shifted or rotated foci): for any $a \neq 1$, letting $w = 4^a \neq 4$ and eliminating $b$ from $t_4(a+bi)$ gives the quartic $w^3(w-4)(x^2+y^2)^2 + 8w^2 x(x^2+y^2) - 2w(w+2)(x^2+y^2) + 1 = 0$. Any Lemniscate of Bernoulli is centrally symmetric about its node, which by reflection symmetry across $\mathbb{R}$ must lie at some $(c, 0) \in \mathbb{R}^2$. Setting $x = u + c$, the cubic terms $4w^2(cw^2 - 4cw + 2)u(u^2+y^2)$ vanish only at $c = \frac{-2}{w(w-4)}$, where the remaining linear term in $u$ equals $\frac{8w(w-2)}{(w-4)^2}u$; this vanishes if and only if $w = 2$, i.e., $a = \frac{1}{2}$.

    \item \textbf{Pure Powers of 2 ($4k = 2^m$, $m \ge 3$, i.e., $k = 2^{m-2} \in \{2, 4, 8, \dots\}$): Closed $m$-Circular Algebraic Curves.}
    For $n = 2^m$ ($m \ge 3$, corresponding to $t_8, t_{16}, t_{32}, \dots$), the multiplier $(2^{m-2})^{-s} = 2^{-(m-2)/2}z^{m-2}$ is a pure power of $z = e^{-i b \ln 2}$:
    \begin{equation}
    t_{2^m}\left(\frac{1}{2} + ib\right) = \frac{-z^m}{2^{m/2}\left(1 - \sqrt{2}z\right)}.
    \end{equation}
    Because numerator and denominator share the single frequency $\ln 2$, each $t_{2^m}(\frac{1}{2}+ib)$ traces a closed rational curve of period $T = \frac{2\pi}{\ln 2} \approx 9.0647$ (Figure \ref{fig:mult4_chat}b). Writing $z_{1,2} = e^{-i(\beta \pm \delta)}$ ($\delta \in (0, \pi)$), the self-intersection condition $t_{2^m}(z_1) = t_{2^m}(z_2)$ reduces to $\sin(m\delta) = \sqrt{2}e^{-i\beta}\sin((m-1)\delta)$, forcing $e^{-i\beta} \in \{\pm 1\}$ ($z_2 = \bar{z}_1$): every self-intersection lies strictly on the real axis at roots $u = \cos\theta \in (-1, 1)$ of the Chebyshev equation $U_{m-1}(u) - \sqrt{2}\,U_{m-2}(u) = 0$ \cite{Rivlin1990}. Since $U_{m-1}(1) - \sqrt{2}\,U_{m-2}(1) = m - \sqrt{2}(m-1)$ changes sign at $m^* = 2 + \sqrt{2} \approx 3.414$, both $t_8$ ($m=3$) and $t_{16}$ ($m=4$) possess \emph{two} real-axis self-intersection nodes ($3$ loops): for $t_8(\frac{1}{2}+ib)$, an inner-loop node at $N_2 = (\frac{1-\sqrt{3}}{4}, 0) \approx (-0.1830, 0)$ ($\theta = \pm 105^\circ$) and a thin nose-loop node at $N_1 = (\frac{1+\sqrt{3}}{4}, 0) \approx (+0.6830, 0)$ ($\theta = \pm 15^\circ$, maximum half-height $0.0301$), whereas every $t_{2^m}$ for $m \ge 4$ has $m - 2$ real-axis nodes and $m - 1$ loops.

    \item \textbf{Non-Powers of 2 ($k \in \{3, 5, 6, 7, \dots\}$, i.e., $t_{12}, t_{20}, t_{24}, \dots$): Precessing Lemniscate Rosettes.}
    When $k$ contains an odd prime factor ($k \neq 2^r$), $\ln k$ and $\ln 2$ are linearly independent over $\mathbb{Q}$. As shown in Figure \ref{fig:mult4_chat}(c) for $t_{12}(\frac{1}{2}+ib) = 3^{-s}t_4(s)$, each term scales $t_4(\frac{1}{2}+ib)$ by $\frac{1}{\sqrt{k}}$ and continuously rotates it around its left focus $F_1 = (0,0)$ at speed $-b\ln k$, densely filling the annulus between $R_{4k,\min} = \frac{\sqrt{2}-1}{2\sqrt{k}}$ and $R_{4k,\max} = \frac{\sqrt{2}+1}{2\sqrt{k}}$.
\end{enumerate}

\begin{figure}[H]
\centering
\includegraphics[width=\textwidth]{mult4_individual_terms_geometry.png}
\caption{Geometric forms of the individual multiples-of-$4$ terms $t_{4k}(\frac{1}{2}+ib)$: (a) the Anchor Lemniscate of Bernoulli $t_4(\frac{1}{2}+ib)$ ($k=1$) with foci $F_1=(0,0)$, $F_2=(1,0)$ and self-intersection node $C_4=(\frac{1}{2},0)$; (b) closed periodic rational curves $t_8, t_{16}$ for pure powers of $2$ ($k=2^r$; note that the thin $\pm 15^\circ$ nose loop of $t_8$ between $N_1 \approx 0.683$ and $0.854$ has half-height $0.030$, making $t_8$ visually appear $2$-looped at macro scale); and (c) the precessing lemniscate rosette $t_{12}(\frac{1}{2}+ib) = 3^{-s}t_4(s)$ ($k=3$) bounded between $R_{12,\min} \approx 0.120$ and $R_{12,\max} \approx 0.697$.}
\label{fig:mult4_chat}
\end{figure}

\subsection{Producing Origin-Centered Circles from Pure Powers and Non-Powers of 2}

Pairing each term with its dyadic double on the critical line $s = \frac{1}{2} + ib$ cancels the $(1 - 2^{1-s})^{-1}$ prefactor denominator against a $(1 - 2^{-s})$ numerator, converting non-circular or off-center trajectories into origin-centered circles via $B(z) = \frac{\sqrt{2}-z}{1-\sqrt{2}z}$ (Figure \ref{fig:pairing_chat}):

\begin{enumerate}
    \item \textbf{First-Level Odd--Even Dyadic Sums $P_m(s) = t_m(s) + t_{2m}(s) = m^{-s}S_2(s)$ (Figure \ref{fig:pairing_chat}a,b):}
    In $t_n(s) = \frac{(-1)^{n-1}}{(1-2^{1-s})n^s}$, every odd index $m$ carries sign $+1$ while its even double $2m$ carries sign $-1$, so their direct sum $t_m + t_{2m}$ forms $(1 - 2^{-s})$. For $m = 1$ (Panel a), adding $t_1$ and $t_2$ cancels their centers to form $P_1 = S_2$ ($\mathcal{R}_1 = \frac{1}{\sqrt{2}} \approx 0.7071$). For $m = 3$ (Panel b), adding the precessing rosettes $t_3$ and $t_6$ cancels their rotating offsets $\mp 3^{-s}$ at every $b$, collapsing them onto $P_3$ ($\mathcal{R}_3 = \frac{1}{\sqrt{6}} \approx 0.4082$).

    \item \textbf{Multiples-of-4 Dyadic Differences $D_{4m}(s) = t_{4m}(s) - t_{8m}(s) = -4^{-s}P_m(s)$ (Figure \ref{fig:pairing_chat}c,d):}
    Because every index $4k$ in the multiples-of-$4$ subseries is even, both $t_{4m}(s)$ and $t_{8m}(s)$ carry the same negative sign $(-1)^{4k-1} = -1$. Consequently, forming $(1 - 2^{-s})$ requires their forward difference rather than their sum:
    \begin{equation}
    D_{4m}(s) = t_{4m}(s) - t_{8m}(s) = -4^{-s}\left(t_m(s) + t_{2m}(s)\right) = -4^{-s}P_m(s).
    \end{equation}
    For $k = 1, 2$ (Panel c), subtracting the tricircular sextic $t_8(\frac{1}{2}+ib)$ from the Anchor Lemniscate $t_4(\frac{1}{2}+ib)$ yields $t_4 - t_8 = \frac{-z^2}{2\sqrt{2}}B(z)$, an origin-centered circle of constant radius $\mathcal{R} = \frac{1}{2\sqrt{2}} \approx 0.3536$. For $k = 3, 6$ (Panel d), subtracting $t_{24} = 3^{-s}t_8$ from $t_{12} = 3^{-s}t_4$ eliminates both the lemniscate radius pulsation and the irrational precession, tracing an origin-centered circle of constant radius $\mathcal{R} = \frac{1}{2\sqrt{6}} \approx 0.2041$.
\end{enumerate}

More generally, applying the dyadic pairing operator $(1 - 2^{-s})$ across every index $n \ge 1$ defines the paired sequence
\begin{equation}
\label{eq:qn_def}
q_n(s) := (1 - 2^{-s})\,t_n(s) = (-1)^{n-1}n^{-s}S_2(s) = \begin{cases} t_m(s) + t_{2m}(s) = P_m(s), & n = m \text{ odd}, \\ t_{2j}(s) - t_{4j}(s), & n = 2j \text{ even}, \end{cases}
\end{equation}
which unites the odd-even sums $P_m(s)$ and even-index forward differences (including $D_{4m}$) into the conditionally convergent series $\sum_{n=1}^\infty q_n(s) = S_2(s)\,\eta(s) = (1 - 2^{-s})\zeta(s)$ for $\operatorname{Re}(s) > 0$ ($s \neq 1 + \frac{2\pi i j}{\ln 2}$). On the critical line $a = \frac{1}{2}$, every term $q_n(\frac{1}{2}+ib)$---including every paired pure power of $2$, namely $q_1 = t_1 + t_2 = S_2$ ($\mathcal{R}_1 = \frac{1}{\sqrt{2}}$) and $q_{2^k} = t_{2^k} - t_{2^{k+1}} = -2^{-ks}S_2$ ($\mathcal{R}_{2^k} = 2^{-(k+1)/2}$ for $k \ge 1$)---traces a concentric origin-centered circle of radius $\frac{1}{\sqrt{2n}}$.

\begin{figure}[H]
\centering
\includegraphics[width=\textwidth]{dyadic_pairing_visual_comparison.png}
\caption{Visual comparison of how dyadic pairing produces origin-centered circles on $a = \frac{1}{2}$ for both pure powers of $2$ (left column) and non-powers of $2$ (right column), with tip-to-tail vectors shown at $b = 1.35$: (a) $t_1 + t_2 = P_1$ ($\mathcal{R}_1 \approx 0.7071$); (b) $t_3 + t_6 = P_3$ ($\mathcal{R}_3 \approx 0.4082$); (c) $t_4 - t_8 = -4^{-s}S_2$ ($\mathcal{R} \approx 0.3536$); and (d) $t_{12} - t_{24} = -4^{-s}P_3$ ($\mathcal{R} \approx 0.2041$).}
\label{fig:pairing_chat}
\end{figure}

Separating the pure powers of $2$ ($n = 2^k$, $k \ge 0$) from the non-powers of $2$ ($n \neq 2^k$, i.e., $n = 2^r m$ with odd $m \ge 3$ and $r \ge 0$) inside $\sum_{n=1}^\infty q_n(s)$ reveals a striking asymmetry when $s = a + ib$ moves off the critical line.

\begin{proposition}[Telescoping Collapse of Paired Powers of $2$ and Off-Line Asymmetry]
\label{prop:dyadic_collapse}
For every $s = a + ib$ with $a > 0$ and $1 - 2^{1-s} \neq 0$, the paired pure-power-of-$2$ subseries converges absolutely and collapses identically to the fixed point $(+1, 0)$, independently of both $a$ and $b$:
\begin{equation}
\label{eq:pure2_collapse}
\sum_{k=0}^\infty q_{2^k}(s) = \big(t_1(s) + t_2(s)\big) + \sum_{k=1}^\infty \big(t_{2^k}(s) - t_{2^{k+1}}(s)\big) = S_2(s)\!\left(1 - \sum_{k=1}^\infty 2^{-ks}\right) = 1.
\end{equation}
Consequently, writing $W(s) := \sum_{n \neq 2^k} q_n(s)$ for the conditionally convergent non-power-of-$2$ remainder yields the global decomposition
\begin{equation}
\label{eq:fixed_nexus_decomp}
(1 - 2^{-s})\,\zeta(s) = S_2(s)\,\eta(s) = 1 + W(s), \qquad W(s) = \sum_{\substack{n=1 \\ n \neq 2^k}}^\infty (-1)^{n-1}n^{-s}S_2(s),
\end{equation}
so that for $a > 0$ ($a \neq 1$), $\zeta(s) = 0$ holds if and only if $W(s) = -1$. Under variations of the abscissa $a > 0$ ($a \neq 1$), the pure-power-of-$2$ sum remains fixed at $(+1, 0)$, whereas every term $q_n(a+ib)$ of $W(a+ib)$ ($n \neq 2^k$) is an origin-centered circle of radius $\frac{1}{\sqrt{2n}}$ if and only if $a = \frac{1}{2}$, unraveling for all $a \neq \frac{1}{2}$ into a precessing annulus of radial thickness $\Delta R_n(a) = 2\min\!\big(|h(a)|, \mathcal{R}(a)\big)n^{-a} > 0$.
\end{proposition}

\begin{proof}
For any integer $K \ge 1$, canceling intermediate terms $\mp t_{2^k}(s)$ ($2 \le k \le K$) in the $K$-th partial sum gives
\[
\big(t_1(s) + t_2(s)\big) + \sum_{k=1}^K \big(t_{2^k}(s) - t_{2^{k+1}}(s)\big) = t_1(s) + 2t_2(s) - t_{2^{K+1}}(s).
\]
Substituting $t_1(s) = (1 - 2^{1-s})^{-1}$ and $2t_2(s) = -2^{1-s}(1 - 2^{1-s})^{-1}$ gives $t_1(s) + 2t_2(s) = \frac{1 - 2^{1-s}}{1 - 2^{1-s}} = 1$ identically for all $s$ away from $1 - 2^{1-s} = 0$. Since $a > 0$ implies $|t_{2^{K+1}}(a+ib)| \le \frac{2^{-(K+1)a}}{|1 - 2^{1-a}|} \to 0$ uniformly in $b \in \mathbb{R}$ as $K \to \infty$, Equation \eqref{eq:pure2_collapse} follows, and subtracting \eqref{eq:pure2_collapse} from $\sum_{n=1}^\infty q_n(s) = S_2(s)\eta(s)$ yields \eqref{eq:fixed_nexus_decomp}. Since $1 - 2^{-s} \neq 0$ for $a > 0$, $(1 - 2^{-s})\zeta(s) = 0$ is equivalent to $W(s) = -1$. Finally, every index $n \neq 2^k$ has an odd prime factor, so $\frac{\ln n}{\ln 2} \notin \mathbb{Q}$; writing $S_2(a+ib) = h(a) + \mathcal{R}(a)e^{i\Phi_a(b)}$ via Proposition \ref{prop:S2} decomposes
\begin{equation}
\label{eq:qn_rosette_split}
q_n(a+ib) = (-1)^{n-1}h(a)\,n^{-a}e^{-ib\ln n} + (-1)^{n-1}\mathcal{R}(a)\,n^{-a}e^{i(\Phi_a(b) - b\ln n)}.
\end{equation}
By Proposition \ref{prop:S2}, $h(a) = 0$ if and only if $a = \frac{1}{2}$, where $|q_n(\frac{1}{2}+ib)| = \frac{1}{\sqrt{2n}}$; for $a \notin \{\frac{1}{2}, 1\}$, Kronecker density on $S^1 \times S^1$ \cite{BohrCourant1914,HardyWright2008} sweeps $|q_n(a+ib)|$ across $\big[\big|\mathcal{R}(a) - |h(a)|\big|n^{-a},\, (\mathcal{R}(a) + |h(a)|)n^{-a}\big]$ exactly as in Corollary \ref{cor:dyadic}.
\end{proof}

Equation \eqref{eq:fixed_nexus_decomp} provides three distinctive geometric advantages for understanding critical-strip behavior compared with both the unpaired decomposition $\zeta(s) = \sum_{k=0}^\infty t_{2^k}(s) + \sum_{n\neq 2^k} t_n(s)$ and the unweighted Dirichlet eta tail $\eta(s) - 1 = \sum_{n=2}^\infty (-1)^{n-1}n^{-s}$:
\begin{itemize}
    \item \textbf{Motionless $(-1, 0)$ Zero Nexus vs.\ Moving Target Circle:}
    Without dyadic pairing, the pure-power-of-$2$ sum $\sum_{k=0}^\infty t_{2^k}(s) = (1 - 2^{-s})^{-1}$ traces an $a$-dependent M\"obius circle (specifically $(x-2)^2 + y^2 = 2$ on $a = \frac{1}{2}$), so $\zeta(s) = 0$ requires the unpaired remainder $\sum_{n\neq 2^k} t_n(s)$ to intersect the reflected circle $-(1 - 2^{-s})^{-1}$ \emph{in phase} at the same ordinate $b$; out-of-phase crossings of that circle occur frequently without $\zeta(s)$ vanishing. Pairing via $(1 - 2^{-s})$ collapses the entire pure-power-of-$2$ tower to $(+1, 0)$ for all $a > 0$ ($a \neq 1$), replacing the moving target circle with the motionless point $(-1, 0)$ and eliminating all false crossings.

    \item \textbf{Concentric Circles vs.\ Off-Line Rosettes (Contrast with Raw $\eta(s) - 1$):}
    In the unweighted eta split $\eta(s) = 1 + \sum_{n=2}^\infty (-1)^{n-1}n^{-s}$, peeling off $+1$ removes only $n = 1$ (leaving all higher powers $2^{-s}, 4^{-s}, \dots$ inside the tail), and each term $(-1)^{n-1}n^{-a}e^{-ib\ln n}$ remains an origin-centered circle for \emph{every} real $a$, offering no termwise geometric distinction at $a = \frac{1}{2}$. Weighting by $S_2(s) = \frac{1-2^{-s}}{1-2^{1-s}}$ telescopes the entire $2^k$ curve hierarchy into $+1$ and embeds functional-equation symmetry ($1 - s = \bar{s}$) into every remaining term via Equation \eqref{eq:qn_rosette_split}: on $a = \frac{1}{2}$, each $q_n(\frac{1}{2}+ib)$ ($n \neq 2^k$) is a $1$-dimensional origin-centered circle whose prime frequency $\ln n$ enters solely through its angular phase $\Phi_2(b) - b\ln n$ (so irrational frequency ratios such as $\frac{\ln 5}{\ln 3} \notin \mathbb{Q}$ convert into radial variation only when two or more circles like $P_3 + P_5$ are summed), whereas shifting to any $a \neq \frac{1}{2}$ turns on $h(a) \neq 0$ (with opposite center-shift signs $h(a) > 0$ for $0 < a < \frac{1}{2}$ and $h(a) < 0$ for $\frac{1}{2} < a < 1$) and unravels every single remaining circle into a $2$-dimensional precessing rosette.

    \item \textbf{Concentration of All $a$-Dependence into $W(a+ib)$:}
    Because the pure-power-of-$2$ sum in \eqref{eq:pure2_collapse} is invariant under $a > 0$ ($a \neq 1$), varying $a$ leaves the target $(-1, 0)$ completely fixed and concentrates all off-critical-line deformation into $W(a+ib)$. Locally near any simple critical-line zero $\rho_0 = \frac{1}{2} + ib_0$ of $\zeta(s)$, Cauchy--Riemann orthogonality $\frac{\partial W}{\partial a}(\rho_0) = -i\frac{\partial W}{\partial b}(\rho_0) = (1 - 2^{-\rho_0})\zeta'(\rho_0) \neq 0$ shears the curve $b \mapsto W(a+ib)$ laterally ($90^\circ$ clockwise relative to its $b$-velocity) off the fixed nexus $(-1, 0)$ as $a$ departs from $\frac{1}{2}$---even though globally, for any fixed $a \in (\frac{1}{2}, 1)$, the trajectory $\{W(a+ib) : b \in \mathbb{R}\}$ remains dense in $\mathbb{C}$ by the Bohr--Courant theorem \cite{BohrCourant1914}.
\end{itemize}

\section{Algebraic Curve Hierarchy, Rationality, and Elliptic Perimeters on the Critical Line}

Historically, the Lemniscate of Bernoulli (1694) \cite{Ayoub1984,Lawrence1972}, the Beta and Gamma integrals (1729--1771) \cite{Euler1730,Euler1772}, the alternating zeta normalization $\zeta(s) = \frac{\eta(s)}{1-2^{1-s}}$ (1749) \cite{Ayoub1974,Euler1749}, and elliptic integral addition theory (1751) \cite{Euler1761,Stillwell2010} were unified largely through Leonhard Euler's eighteenth-century investigations. Under $t = u^{1/4}$, Bernoulli's lemniscate arc-length integral $\int_0^1 \frac{dt}{\sqrt{1-t^4}}$ reduces to $\frac{1}{4}B(\frac{1}{4},\frac{1}{2}) = \frac{\Gamma(1/4)\Gamma(1/2)}{4\Gamma(3/4)}$ \cite{WhittakerWatson1927}, which combines with $\Gamma(\frac{1}{4})\Gamma(\frac{3}{4}) = \pi\sqrt{2}$ to yield Gauss's lemniscate constant $\varpi = \frac{\Gamma(1/4)^2}{2\sqrt{2\pi}}$---the same $\Gamma(\frac{1}{4})$ value that appears at the symmetry point $s = \frac{1}{2}$ of Riemann's completed zeta function $\xi(s) = \frac{1}{2}s(s-1)\pi^{-s/2}\Gamma(\frac{s}{2})\zeta(s)$ \cite{Edwards1974,Titchmarsh1986}. In this section, we prove that this classical structure extends across the entire pure-power-of-$2$ hierarchy $\{t_{2^k}(\frac{1}{2}+ib)\}_{k\ge 0}$ on the critical line.

\subsection{\texorpdfstring{The Gamma Function and the Exact Arc Length of $t_4(\frac{1}{2}+ib)$}{The Gamma Function and the Exact Arc Length of t4(1/2+ib)}}

Centered at its self-intersection node $C_4 = (\frac{1}{2}, 0)$, the anchor lemniscate $t_4(\frac{1}{2}+ib) = \frac{1}{2} + \rho(b)e^{i\alpha(b)}$ satisfies $\rho^2 = A^2\cos(2\alpha)$ with semi-axis $A = \frac{1}{\sqrt{2}} = \mathcal{R}(\frac{1}{2})$, giving the polar arc-length element
\begin{equation}
\label{eq:ds4_polar}
ds_4 = \sqrt{\rho^2 + \left(\frac{d\rho}{d\alpha}\right)^2}\,|d\alpha| = \frac{A}{\sqrt{\cos(2\alpha)}}\,|d\alpha| = \frac{|d\alpha|}{\sqrt{2\cos(2\alpha)}}.
\end{equation}
Simultaneously, differentiating $t_4(\frac{1}{2}+ib) = \frac{-z^2}{2(1-\sqrt{2}z)}$ with respect to $\theta = b\ln 2$ ($z = e^{-i\theta}$) reveals a pointwise velocity--modulus duality linking the speed of $t_4$ to the instantaneous modulus $|t_n(\frac{1}{2}+ib)|$ of every term in the series:
\begin{equation}
\frac{dt_4}{d\theta} = \frac{i z^2(2 - \sqrt{2}z)}{2(1-\sqrt{2}z)^2} = -i z\,B(z)\,t_2\left(\frac{1}{2}+ib\right) \implies \left|\frac{dt_4}{d\theta}\right| = \left|t_2\left(\frac{1}{2}+ib\right)\right| = \sqrt{\frac{n}{2}}\,\left|t_n\left(\frac{1}{2}+ib\right)\right|,
\end{equation}
so that
\begin{equation}
\label{eq:ds4_theta}
ds_4 = \left|\frac{dt_4}{d\theta}\right|d\theta = \frac{d\theta}{\sqrt{6 - 4\sqrt{2}\cos\theta}} = \sqrt{\frac{n}{2}}\,\left|t_n\left(\frac{1}{2}+ib\right)\right|d\theta \qquad (\forall n \in \mathbb{N}).
\end{equation}

Integrating $ds_4$ over one fundamental period $\theta \in [0, 2\pi]$ ($b \in [0, \frac{2\pi}{\ln 2}]$) traces all four quadrants of the figure-eight ($\alpha \in [-\frac{\pi}{4}, \frac{\pi}{4}]$ and $\alpha \in [\frac{3\pi}{4}, \frac{5\pi}{4}]$). Substituting $2\alpha = \phi$ and applying Euler's Beta identity $B(x,y) = 2\int_0^{\pi/2}(\cos\phi)^{2x-1}(\sin\phi)^{2y-1}d\phi$ $= \frac{\Gamma(x)\Gamma(y)}{\Gamma(x+y)}$ together with $\Gamma(\frac{1}{4})\Gamma(\frac{3}{4}) = \pi\sqrt{2}$ and $\Gamma(\frac{1}{2}) = \sqrt{\pi}$ gives the exact perimeter $\mathcal{L}(t_4)$ and period-integrated modulus of $t_n(\frac{1}{2}+ib)$:
\begin{equation}
\label{eq:L_t4}
\begin{aligned}
\mathcal{L}(t_4) &= 4\int_0^{\pi/4}\frac{d\alpha}{\sqrt{2\cos(2\alpha)}} = \frac{\sqrt{2}}{2}\,B\!\left(\frac{1}{4}, \frac{1}{2}\right) = \frac{\Gamma(1/4)^2}{2\sqrt{\pi}} \approx 3.70815, \\
\int_0^{2\pi}\left|t_n\!\left(\frac{1}{2}+ib\right)\right|d\theta &= \sqrt{\frac{2}{n}}\,\mathcal{L}(t_4) = \frac{\Gamma(1/4)^2}{\sqrt{2\pi n}} \qquad (\forall n \in \mathbb{N}).
\end{aligned}
\end{equation}
Notice that the critical-line semi-axis $A = \frac{1}{\sqrt{2}}$ cancels the $\sqrt{2}$ denominator in Gauss's lemniscate constant $\varpi = \frac{\Gamma(1/4)^2}{2\sqrt{2\pi}}$, yielding $\mathcal{L}(t_4) = \sqrt{2}\varpi = \frac{\Gamma(1/4)^2}{2\Gamma(1/2)}$.

\subsection{\texorpdfstring{Integer Cartesian Polynomials $Q_k(W)$, Signed Area, and Uniqueness of $a = \frac{1}{2}$}{Integer Cartesian Polynomials Qk(W), Signed Area, and Uniqueness of a = 1/2}}

When $t_{2^k}(\frac{1}{2}+ib) = \frac{-z^k}{2^{k/2}(1-\sqrt{2}z)}$ ($k \ge 1$) is written in terms of the unit-circle parameter $z = e^{-i\theta}$ ($\theta = b\ln 2$)---where origin inversion $w \mapsto 1/\bar{w}$ maps $t_{2^k}(\frac{1}{2}+ib)$ to the classical two-arm epitrochoid $2^{(k+1)/2}z^{k-1} - 2^{k/2}z^k$ \cite{Lawrence1972}---irrational powers of $\sqrt{2}$ appear throughout the parametrization. Passing to the native Dirichlet variable $\lambda := 2^{-s} = \frac{z}{\sqrt{2}}$ reveals directly why every radical cancels upon eliminating $b$: for every $k \ge 1$,
\begin{equation}
t_{2^k}(s) = \frac{-\lambda^k}{1 - 2\lambda}, \qquad \text{with} \quad |\lambda|^2 = \lambda\bar{\lambda} = \frac{1}{2} \quad \text{on } \operatorname{Re}(s) = \frac{1}{2}.
\end{equation}
Let $(x, y) = (\operatorname{Re} t_{2^k}, \operatorname{Im} t_{2^k})$ and define the universal dyadic radial variable $W := 2^k(x^2 + y^2)$. Since $|t_{2^k}(\frac{1}{2}+ib)|^2 = \frac{2^{-k}}{|1 - 2\lambda|^2}$, we have $W = \frac{1}{|1 - 2\lambda|^2} = \frac{1}{3 - 2\sqrt{2}\cos\theta} > 0$. Multiplying numerator and denominator of $t_{2^k}$ by $(1 - 2\bar{\lambda})$ and applying $2\lambda\bar{\lambda} = 1$ clears the denominator into a two-term polynomial in $\lambda$:
\begin{equation}
\label{eq:tk_lambda_poly}
t_{2^k}\!\left(\frac{1}{2}+ib\right) = \frac{-\lambda^k(1 - 2\bar{\lambda})}{|1 - 2\lambda|^2} = W\big(\lambda^{k-1} - \lambda^k\big).
\end{equation}
Setting $\mu := 2W\lambda$ and $\bar{\mu} := 2W\bar{\lambda}$, the identity $\frac{1}{W} = |1 - 2\lambda|^2 = 3 - 2(\lambda + \bar{\lambda})$ gives $\mu + \bar{\mu} = 3W - 1$, while $\mu\bar{\mu} = 4W^2|\lambda|^2 = 2W^2$. By Vieta's formulas, $\mu$ and $\bar{\mu}$ are the two roots of the integer-coefficient quadratic
\begin{equation}
\label{eq:vieta_quadratic}
M^2 - (3W - 1)M + 2W^2 = 0.
\end{equation}

\begin{theorem}[Integer Polynomial Hierarchy]
\label{thm:poly_tower}
On the critical line $a = \frac{1}{2}$, every dyadic curve $t_{2^k}(\frac{1}{2}+ib)$ ($k \ge 1$) traces a Zariski-dense subset of an irreducible $k$-circular algebraic curve of degree $2k$ over $\mathbb{Z}$ given by
\begin{equation}
\label{eq:master_cartesian}
2^{k+1}\,W^{k-1}\,x = Q_k(W), \qquad W = 2^k(x^2 + y^2),
\end{equation}
where $Q_k(W) \in \mathbb{Z}[W]$ is the monic integer polynomial with constant term $Q_k(0) = (-1)^{k-1}$ generated from $Q_1(W) = W + 1$ and $Q_2(W) = W^2 + 4W - 1$ by the three-term linear recurrence
\begin{equation}
\label{eq:Qk_recurrence}
Q_{k+1}(W) = (3W - 1)\,Q_k(W) - 2W^2\,Q_{k-1}(W) \qquad (k \ge 2),
\end{equation}
with ordinary generating function $\sum_{k=1}^\infty Q_k(W)t^k = \frac{t(W+1) - 2Wt^2(W-1)}{1 - (3W-1)t + 2W^2 t^2}$.
\end{theorem}

\begin{proof}
We establish the recurrence, projective degree, and irreducibility in three steps.
\begin{enumerate}
    \item \emph{Recurrence and integrality.} Scaling Equation \eqref{eq:tk_lambda_poly} by $2^k W^{k-1}$ gives $2^k W^{k-1}t_{2^k} = 2W\mu^{k-1} - \mu^k$. Taking twice the real part ($2x = t_{2^k} + \overline{t_{2^k}}$) yields
    \[
    2^{k+1}W^{k-1}x = \big(2W\mu^{k-1} - \mu^k\big) + \big(2W\bar{\mu}^{k-1} - \bar{\mu}^k\big) =: Q_k(W).
    \]
    (Equivalently, since $\mu = \sqrt{2}W e^{-i\theta}$, $Q_k(W) = 2^{\frac{k}{2}+1}W^k[\sqrt{2}\,T_{k-1}(\cos\theta) - T_k(\cos\theta)]$ in terms of Chebyshev polynomials of the first kind \cite{Rivlin1990}.) Using $\mu^0 + \bar{\mu}^0 = 2$, $\mu + \bar{\mu} = 3W - 1$, and $\mu^2 + \bar{\mu}^2 = (3W-1)^2 - 4W^2 = 5W^2 - 6W + 1$, direct substitution gives $Q_1(W) = W + 1$ and $Q_2(W) = W^2 + 4W - 1$. Because both $\mu^k$ and $\bar{\mu}^k$ satisfy $M^{k+1} = (3W-1)M^k - 2W^2 M^{k-1}$ by Equation \eqref{eq:vieta_quadratic}, their linear combination $Q_k(W)$ satisfies Equation \eqref{eq:Qk_recurrence} for all $k \ge 2$. Induction from $Q_1, Q_2$ confirms that $Q_k(W) \in \mathbb{Z}[W]$ is monic of degree $k$ with $Q_k(0) = (-1)^{k-1}$, and summing \eqref{eq:Qk_recurrence} against $t^{k+1}$ gives the generating function.

    \item \emph{Degree and $k$-circularity.} Write $F_k(x,y) := Q_k(W) - 2^{k+1}W^{k-1}x \in \mathbb{Z}[x,y]$. Since $Q_k(W)$ is monic of degree $k$ in $W = 2^k(x^2+y^2)$, $Q_k(W)$ has degree $2k$ with homogeneous leading form $2^{k^2}(x^2+y^2)^k = 2^{k^2}(x+iy)^k(x-iy)^k$, whereas $2^{k+1}W^{k-1}x$ has degree $2k - 1$. Homogenizing in $[X:Y:Z] \in \mathbb{P}^2(\mathbb{C})$ shows that $F_k = 0$ has degree $2k$ and passes through the circular points at infinity $[1:\pm i:0]$ with multiplicity $k$ ($k$-circular \cite{Hilton1920}).

    \item \emph{Irreducibility over $\mathbb{C}$.} In isotropic coordinates $\xi = x+iy$ and $\eta = x-iy$, we have $\mathbb{C}[x,y] = \mathbb{C}[\xi,\eta]$ and $W = 2^k\xi\eta$. Setting $\xi = 0$ gives $W = 0$ and $F_k|_{\xi=0} = Q_k(0) = (-1)^{k-1} \neq 0$, so $\xi \nmid F_k$. Substituting $\eta = \frac{W}{2^k\xi}$ ($2x = \xi + \frac{W}{2^k\xi}$) and multiplying by $-\xi$ maps $F_k$ to the quadratic
    \[
    P(\xi, W) := 2^k W^{k-1}\xi^2 - Q_k(W)\xi + W^k \in \mathbb{C}[W][\xi],
    \]
    which is primitive over $\mathbb{C}[W]$ because $Q_k(0) \neq 0$. By Gauss's lemma, $F_k$ is irreducible in $\mathbb{C}[\xi,\eta]$ unless $P(\xi, W)$ factors in $\mathbb{C}(W)[\xi]$, which requires its discriminant $\Delta(W) = Q_k(W)^2 - 2^{k+2}W^{2k-1}$ to be a square in $\mathbb{C}[W]$. Letting $D_k := (2W\mu^{k-1}-\mu^k) - (2W\bar{\mu}^{k-1}-\bar{\mu}^k)$, the Vieta relations $\mu+\bar{\mu} = 3W-1$ and $\mu\bar{\mu} = 2W^2$ give $Q_k(W)^2 - D_k^2 = 4(\mu\bar{\mu})^{k-1}\big(4W^2 - 2W(\mu+\bar{\mu}) + \mu\bar{\mu}\big) = 2^{k+2}W^{2k-1}$, so $\Delta(W) = D_k^2$. Factoring $(\mu - \bar{\mu})$ out of $D_k$ via $\mu^m - \bar{\mu}^m = (\mu - \bar{\mu})\sum_{j=0}^{m-1}\mu^j\bar{\mu}^{m-1-j}$ expresses $D_k = (\mu - \bar{\mu})R_k(W)$ for a symmetric polynomial $R_k(W) \in \mathbb{Z}[W]$ (vanishing at the real-axis self-intersection nodes of $t_{2^k}$). Since $(\mu - \bar{\mu})^2 = (3W-1)^2 - 8W^2 = W^2 - 6W + 1$, we obtain
    \[
    \Delta(W) = (W^2 - 6W + 1)\,R_k(W)^2.
    \]
    At the periapsis $W_- = 3 - 2\sqrt{2}$ ($\theta = \pi$), $W^2 - 6W + 1 = (W - W_-)(W - W_+)$ has a simple root, while $\mu = \bar{\mu} = -\sqrt{2}W_-$ gives $R_1(W_-) = -1$ and $R_k(W_-) = \mu^{k-2}W_-\big(2(k-1) + k\sqrt{2}\big) \neq 0$ for $k \ge 2$. Thus $\Delta(W)$ vanishes to odd order $1$ at $W_-$ and is not a square in $\mathbb{C}[W]$, proving irreducibility in $\mathbb{C}[x,y]$. Because $\theta \mapsto t_{2^k}(\frac{1}{2}+ib)$ is nonconstant, its image is infinite and hence Zariski-dense in $F_k(x,y) = 0$. \qedhere
\end{enumerate}
\end{proof}

\begin{corollary}[Signed Area and Zero-Sum Law]
\label{cor:signed_area}
Over one fundamental period $\theta = b\ln 2 \in [0, 2\pi]$, the oriented Green's-theorem signed area $\mathcal{A}_{\mathrm{signed}}(\gamma) = \frac{1}{2}\int_0^{2\pi}\operatorname{Im}\!\big(\overline{\gamma(\theta)}\,\gamma'(\theta)\big)\,d\theta$ enclosed by $t_{2^k}(\frac{1}{2}+ib)$ is $\mathcal{A}_{\mathrm{signed}}(t_1) = 2\pi$ for $k = 0$ and
\begin{equation}
\label{eq:signed_area}
\mathcal{A}_{\mathrm{signed}}\!\left(t_{2^k}\!\left(\frac{1}{2}+ib\right)\right) = \frac{2 - k}{2^k}\,\pi \qquad (k \ge 1), \qquad \text{with} \quad \sum_{k=1}^\infty \mathcal{A}_{\mathrm{signed}}\!\left(t_{2^k}\!\left(\frac{1}{2}+ib\right)\right) = 0.
\end{equation}
\end{corollary}

\begin{proof}
For any smooth $2\pi$-periodic curve $\gamma(\theta) = \sum_{n \in \mathbb{Z}} c_n e^{in\theta}$, orthogonality of $\{e^{in\theta}\}$ gives Parseval's area formula $\mathcal{A}_{\mathrm{signed}}(\gamma) = \pi\sum_{n\in\mathbb{Z}} n|c_n|^2$. On $|z| = 1$ ($z = e^{-i\theta}$), $|(\sqrt{2}z)^{-1}| = \frac{1}{\sqrt{2}} < 1$, so expanding $(1 - \sqrt{2}z)^{-1} = -\sum_{m=1}^\infty 2^{-m/2}e^{im\theta}$ gives $t_1(\frac{1}{2}+ib) = -\sum_{m=1}^\infty 2^{-m/2}e^{im\theta}$ and $t_{2^k}(\frac{1}{2}+ib) = \sum_{m=1}^\infty 2^{-(k+m)/2}e^{i(m-k)\theta}$ for $k \ge 1$. Using $\sum_{m=1}^\infty 2^{-m} = 1$ and $\sum_{m=1}^\infty m\,2^{-m} = 2$, Parseval's formula yields $\mathcal{A}_{\mathrm{signed}}(t_1) = \pi\sum_{m=1}^\infty m\,2^{-m} = 2\pi$ and, for $k \ge 1$,
\[
\mathcal{A}_{\mathrm{signed}}\!\left(t_{2^k}\!\left(\frac{1}{2}+ib\right)\right) = \pi\sum_{m=1}^\infty (m - k)\,2^{-(k+m)} = \frac{\pi}{2^k}\Big(\sum_{m=1}^\infty m\,2^{-m} - k\sum_{m=1}^\infty 2^{-m}\Big) = \frac{2 - k}{2^k}\,\pi.
\]
Summing over $k \ge 1$ gives $\pi\big(2\sum_{k=1}^\infty 2^{-k} - \sum_{k=1}^\infty k\,2^{-k}\big) = \pi(2 - 2) = 0$.
\end{proof}

Inverting the even-index circle differences $q_{2^k}(s) = t_{2^k}(s) - t_{2^{k+1}}(s) = -2^{-ks}S_2(s)$ ($k \ge 1$) from Equation \eqref{eq:qn_def} constructs the algebraic curve tower $\{t_{2^k}\}_{k\ge 1}$ forward from $t_2(s) = 1 - S_2(s)$ by sequential phase-locked circle addition:
\begin{equation}
\label{eq:circle_step}
\begin{aligned}
t_{2^{k+1}}(s) &= t_{2^k}(s) + \mathcal{C}_{2^k}(s), \qquad \mathcal{C}_{2^k}(s) := 2^{-ks}S_2(s), \\
t_{2^k}(s) &= 1 - S_2(s) + \sum_{j=1}^{k-1}\mathcal{C}_{2^j}(s) = -\sum_{j=k}^\infty \mathcal{C}_{2^j}(s)
\end{aligned}
\end{equation}
for $\operatorname{Re}(s) > 0$ (while $(1 - 2^{1-s})t_{2^k}(s) = -2^{-ks}$ gives the dual half-scale step $t_{2^{k+1}}(s) = \frac{1}{2}t_{2^k}(s) + \frac{1}{2}2^{-ks}$). Evaluating $t_{2^k}(\frac{1}{2}+ib)$ and $\mathcal{C}_{2^k}(\frac{1}{2}+ib) = 2^{-(k+1)/2}z^k B(z)$ at the \emph{same} ordinate $b$ locks their phases through $\theta = b\ln 2$, collapsing what would otherwise be a $2$-dimensional Minkowski band onto the degree-$2(k+1)$ curve $t_{2^{k+1}}(\frac{1}{2}+ib)$ (whereas an arithmetic $+4$ step such as $t_{12}(s) - t_8(s) = 4^{-s}\frac{2^{-s}-3^{-s}}{1-2^{1-s}}$ mixes the incommensurable frequencies $\ln 2$ and $\ln 3$ into an annular band). Moreover, because all dyadic terms share $W = |1 - 2\lambda|^{-2}$ at fixed $b$, scaling $\operatorname{Re}(t_{2^{k+1}}) = \operatorname{Re}(t_{2^k}) + \operatorname{Re}(\mathcal{C}_{2^k})$ by $2^{k+2}W^k$ updates $Q_k(W)$ via $Q_{k+1}(W) = 2W\,Q_k(W) + G_k(W)$, where $G_k(W) := 2^{k+2}W^k\operatorname{Re}\mathcal{C}_{2^k}(\frac{1}{2}+ib) \in \mathbb{Z}[W]$ satisfies $G_1(W) = -(W-1)^2$ and $G_k(W) = (W-1)Q_k(W) - 2W^2Q_{k-1}(W)$ ($k \ge 2$). Geometrically, this circle-addition ladder explains Corollary \ref{cor:signed_area} without Fourier series (Figure \ref{fig:circle_addition}):

\begin{proposition}[Winding Topology and Signed-Area Replacement]
\label{prop:circle_area}
On the critical line $s = \frac{1}{2} + ib$ ($\theta = b\ln 2 \in [0, 2\pi]$), each circle increment $\mathcal{C}_{2^k}(\frac{1}{2}+ib) = 2^{-(k+1)/2}e^{-ik\theta}B(e^{-i\theta})$ ($k \ge 1$) has constant modulus $\mathcal{R}_{2^k} = 2^{-(k+1)/2}$, instantaneous angular velocity
\begin{equation}
\label{eq:circle_ang_vel}
\frac{d}{d\theta}\arg \mathcal{C}_{2^k}\!\left(\frac{1}{2}+ib\right) = \frac{1}{3 - 2\sqrt{2}\cos\theta} - k,
\end{equation}
and net winding number $N_k = 1 - k$ around $(0,0)$. In particular:
\begin{enumerate}
    \item \textbf{Semicircle Folding at $k = 1$ ($t_2 \to t_4$):} For $k = 1$, $\mathcal{C}_2(\frac{1}{2}+ib) = \frac{1}{2}zB(z)$ has net winding $N_1 = 0$ and stationary points at $\theta = \frac{\pi}{4}$ ($\mathcal{C}_2 = -\frac{i}{2}$) and $\theta = \frac{7\pi}{4}$ ($\mathcal{C}_2 = +\frac{i}{2}$), oscillating twice along the left semicircle $\{\frac{1}{2}e^{i\psi} : \psi \in [\frac{\pi}{2}, \frac{3\pi}{2}]\}$ ($\operatorname{Re} w \le 0$) to fold the circle $t_2$ into the figure-eight Bernoulli lemniscate $t_4$.
    \item \textbf{Exact Signed-Area Replacement ($k \ge 1$):} Under $t_{2^{k+1}} = t_{2^k} + \mathcal{C}_{2^k}$, the Green's-theorem cross-term between $t_{2^k}$ and $\mathcal{C}_{2^k}$ equals $-\mathcal{A}_{\mathrm{signed}}(t_{2^k})$, canceling the base curve's signed area identically so that $\mathcal{A}_{\mathrm{signed}}(t_{2^{k+1}})$ equals the winding area of the single added circle $\mathcal{C}_{2^k}$ alone:
    \begin{equation}
    \label{eq:area_replacement}
    \mathcal{A}_{\mathrm{signed}}\!\left(t_{2^{k+1}}\!\left(\frac{1}{2}+ib\right)\right) = \mathcal{A}_{\mathrm{signed}}\!\left(\mathcal{C}_{2^k}\!\left(\frac{1}{2}+ib\right)\right) = N_k\,\pi\,\mathcal{R}_{2^k}^2 = \frac{1 - k}{2^{k+1}}\,\pi.
    \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Differentiating $\log B(e^{-i\theta}) = \log(\sqrt{2} - e^{-i\theta}) - \log(1 - \sqrt{2}e^{-i\theta})$ gives $\frac{d}{d\theta}\arg B(e^{-i\theta}) = \frac{1}{3 - 2\sqrt{2}\cos\theta} > 0$, whose integral over $[0, 2\pi]$ is $+2\pi$ (winding $+1$), while $e^{-ik\theta}$ contributes $-k$, establishing Equation \eqref{eq:circle_ang_vel} and $N_k = 1 - k$. For $k = 1$, $\frac{d}{d\theta}\arg\mathcal{C}_2 = 0$ holds if and only if $\cos\theta = \frac{1}{\sqrt{2}}$, i.e., $\theta \in \{\frac{\pi}{4}, \frac{7\pi}{4}\}$ where $\mathcal{C}_2 = \mp\frac{i}{2}$; since $\mathcal{C}_2(0) = \mathcal{C}_2(\pi) = -\frac{1}{2}$ and $\operatorname{Re}\mathcal{C}_2 = \frac{\sqrt{2}\cos\theta - 1 - \cos 2\theta}{2(3 - 2\sqrt{2}\cos\theta)} = \frac{-(\sqrt{2}\cos\theta - 1)^2}{2(3 - 2\sqrt{2}\cos\theta)} \le 0$, $\mathcal{C}_2$ sweeps the left semicircle once in each direction, enclosing zero net area.

For (2), associate to $2\pi$-periodic curves $f(\theta) = \sum_{n\in\mathbb{Z}} a_n e^{in\theta}$ and $g(\theta) = \sum_{n\in\mathbb{Z}} b_n e^{in\theta}$ the Hermitian signed-area form $\mathcal{Q}(f, g) := \frac{1}{2}\int_0^{2\pi}\operatorname{Im}\!\big(\overline{f(\theta)}g'(\theta)\big)\,d\theta = \pi\sum_{n\in\mathbb{Z}} n\,\overline{a_n}b_n$, which expands $\mathcal{A}_{\mathrm{signed}}(f + g) = \mathcal{A}_{\mathrm{signed}}(f) + 2\operatorname{Re}\mathcal{Q}(f, g) + \mathcal{A}_{\mathrm{signed}}(g)$. From Corollary \ref{cor:signed_area}, $t_{2^k}(\frac{1}{2}+ib) = \sum_{n=1-k}^\infty 2^{-(2k+n)/2}e^{in\theta}$ and $t_{2^{k+1}}(\frac{1}{2}+ib) = \sum_{n=-k}^\infty 2^{-(2k+2+n)/2}e^{in\theta}$. On every shared harmonic $n \ge 1 - k$, the Fourier coefficient of $t_{2^{k+1}}$ is $\frac{1}{2}$ that of $t_{2^k}$ (while $t_{2^k}$ has zero $n = -k$ harmonic), so $\mathcal{Q}(t_{2^k}, t_{2^{k+1}}) = \frac{1}{2}\mathcal{A}_{\mathrm{signed}}(t_{2^k})$. Writing $\mathcal{C}_{2^k} = t_{2^{k+1}} - t_{2^k}$ gives $2\operatorname{Re}\mathcal{Q}(t_{2^k}, \mathcal{C}_{2^k}) = 2(\frac{1}{2} - 1)\mathcal{A}_{\mathrm{signed}}(t_{2^k}) = -\mathcal{A}_{\mathrm{signed}}(t_{2^k})$, canceling $\mathcal{A}_{\mathrm{signed}}(t_{2^k})$ in $\mathcal{A}_{\mathrm{signed}}(t_{2^k} + \mathcal{C}_{2^k})$ and leaving $\mathcal{A}_{\mathrm{signed}}(t_{2^{k+1}}) = \mathcal{A}_{\mathrm{signed}}(\mathcal{C}_{2^k}) = N_k\pi\mathcal{R}_{2^k}^2 = \frac{1-k}{2^{k+1}}\pi$.
\end{proof}

\begin{figure}[H]
\centering
\includegraphics[width=\textwidth]{circle_addition_hierarchy.png}
\caption{Phase-locked epicyclic circle addition $t_{2^{k+1}}(s) = t_{2^k}(s) + \mathcal{C}_{2^k}(s)$ on $\operatorname{Re}(s) = \frac{1}{2}$, with tip-to-tail vectors and translated epicycle circles (dash-dotted) shown at $b_0 = 0.65$: (a) $\mathcal{C}_2$ ($N_1 = 0$) oscillates along the left semicircle $\operatorname{Re} w \le 0$ of $|w| = \frac{1}{2}$, folding the circle $t_2$ into the zero-area Bernoulli lemniscate $t_4$; (b) adding $\mathcal{C}_4$ ($\mathcal{R} = \frac{1}{2\sqrt{2}}$, $N_2 = -1$) unfolds $t_4$ into the sextic $t_8$ with area $-\frac{\pi}{8}$; (c) adding $\mathcal{C}_8$ ($\mathcal{R} = \frac{1}{4}$, $N_3 = -2$) halves $\mathcal{R}^2$ while doubling winding to preserve signed area $-\frac{\pi}{8}$ and rotates $\frac{dt_8}{d\theta}$ without changing perimeter $\mathcal{L} \approx 3.57602$ to form the isometric octic $t_{16}$; and (d) chaining $(1,0) - S_2 + \mathcal{C}_2 + \mathcal{C}_4 + \mathcal{C}_8$ generates $t_2, t_4, t_8, t_{16}$ simultaneously.}
\label{fig:circle_addition}
\end{figure}

\begin{theorem}[Arithmetic Characterization of the Critical Line]
\label{thm:rationality}
Fix any integer $k \ge 1$ and real abscissa $a \in (0, 1)$. The Zariski closure in $\mathbb{R}^2$ of the curve traced by $t_{2^k}(a + ib)$ ($b \in \mathbb{R}$) is defined by a polynomial in $\mathbb{Q}[x,y]$ if and only if $4^a \in \mathbb{Q}$. Consequently, $a = \frac{1}{2}$ is the unique rational abscissa in $(0, 1)$ on which $t_{2^k}(a + ib)$ is defined over $\mathbb{Q}$, and the unique real abscissa in $(0, 1)$ where both functional-equation partners $a$ and $1 - a$ yield integer base parameters $4^a, 4^{1-a} \in \mathbb{Z}$.
\end{theorem}

\begin{proof}
Let $w := 4^a \in (1, 4)$ and $\lambda := 2^{-(a+ib)}$, so $w\lambda\bar{\lambda} = 1$. Writing $r^2 := x^2 + y^2$ and $V := w^k r^2 = |1 - 2\lambda|^{-2}$, rationalizing $t_{2^k}(a+ib) = \frac{-\lambda^k}{1-2\lambda}$ gives $t_{2^k} = V\big(\frac{2}{w}\lambda^{k-1} - \lambda^k\big)$. Setting $\nu := 2wV\lambda$ and $\bar{\nu} := 2wV\bar{\lambda}$, expanding $\frac{1}{V} = 1 + \frac{4}{w} - 2(\lambda+\bar{\lambda})$ gives $\nu + \bar{\nu} = (w+4)V - w$ and $\nu\bar{\nu} = 4wV^2$, so $\nu, \bar{\nu}$ satisfy $M^2 - \big((w+4)V - w\big)M + 4wV^2 = 0$. Scaling $2x = t_{2^k} + \overline{t_{2^k}}$ by $2^k w^k V^{k-1}$ produces the polynomial equation
\[
P_k(V; w) - 2^{k+1}w^k V^{k-1}x = 0, \qquad P_k(V; w) := \big(4V\nu^{k-1} - \nu^k\big) + \big(4V\bar{\nu}^{k-1} - \bar{\nu}^k\big) \in \mathbb{Z}[w, V],
\]
generated from $P_1(V;w) = (4-w)V + w$ and $P_2(V;w) = w(4-w)V^2 + 2w(w+2)V - w^2$ by the recurrence
\begin{equation}
\label{eq:Pk_w_recurrence}
P_{k+1}(V; w) = \big((w + 4)V - w\big)\,P_k(V; w) - 4wV^2\,P_{k-1}(V; w) \qquad (k \ge 2).
\end{equation}
As in Step 3 of Theorem \ref{thm:poly_tower}, passing to $\xi = x+iy$, $\eta = \frac{V}{w^k\xi}$ yields $2^k w^k V^{k-1}\xi^2 - P_k(V;w)\xi + 2^k V^k = 0$, whose discriminant factors via $(\nu - \bar{\nu})^2 = \big((w+4)V - w\big)^2 - 16wV^2$ as
\[
\Delta_w(V) = P_k(V;w)^2 - 2^{2k+2}w^k V^{2k-1} = \Big[\big((w+4)V - w\big)^2 - 16wV^2\Big]\,R_{k,w}(V)^2.
\]
At the periapsis $V_- = \frac{w}{(\sqrt{w}+2)^2}$ ($\lambda = -\frac{1}{\sqrt{w}}$), the bracketed quadratic has a simple root (since $V_+ = \frac{w}{(\sqrt{w}-2)^2} \neq V_-$ for $w \neq 4$), while $\nu = \bar{\nu} = -2\sqrt{w}V_-$ gives $R_{1,w}(V_-) = -1$ and $R_{k,w}(V_-) = \nu^{k-2}V_-\big(4(k-1) + 2k\sqrt{w}\big) \neq 0$ for $k \ge 2$. Hence $P_k(V;w) - 2^{k+1}w^k V^{k-1}x$ is irreducible over $\mathbb{C}$ and generates the ideal of the curve; dividing by $P_k(0;w) = (-1)^{k-1}w^k \neq 0$ normalizes its constant term to $+1$ and fixes every coefficient of the resulting polynomial $F_{k,w}(x,y) \in \mathbb{Q}(w)[x,y]$ uniquely.

For $k = 1$, $F_{1,w}(x,y) = (4-w)r^2 - 4x + 1$ lies in $\mathbb{Q}[x,y]$ if and only if $w \in \mathbb{Q}$. For $k \ge 2$, reducing Equation \eqref{eq:Pk_w_recurrence} modulo $V^2$ drops $-4wV^2 P_{k-1}$, and induction from $k = 2$ gives
\[
P_k(V; w) \equiv (-1)^{k-1}w^k + (-1)^k w^{k-1}(kw + 4k - 4)V \pmod{V^2},
\]
while matching $V^k$ coefficients in \eqref{eq:Pk_w_recurrence} gives leading term $w^{k-1}(4 - w)V^k$. Substituting $V = w^k r^2$ and dividing by $(-1)^{k-1}w^k$ yields the normalized $r^2$-coefficient $c_{r^2} = -w^{k-1}(kw + 4k - 4)$ and top-degree coefficient ratio $\frac{c_{(r^2)^k}}{c_{x(r^2)^{k-1}}} = \frac{w^{k-1}(w-4)}{2^{k+1}}$. If $F_{k,w} \in \mathbb{Q}[x,y]$, then $c_{r^2}$ and $\frac{c_{(r^2)^k}}{c_{x(r^2)^{k-1}}}$ are rational, so their quotient $\frac{-(w-4)}{2^{k+1}(kw + 4k - 4)}$ lies in $\mathbb{Q}$; since the M\"obius map $w \mapsto \frac{w-4}{kw + 4k - 4}$ has determinant $8k - 4 \neq 0$, this forces $w = 4^a \in \mathbb{Q}$ (and conversely $w \in \mathbb{Q} \implies F_{k,w} \in \mathbb{Q}[x,y]$). Finally, for $a = \frac{p}{q} \in \mathbb{Q} \cap (0,1)$ with $\gcd(p,q)=1$, $2^{2p/q} \in \mathbb{Q}$ implies $q \mid 2p$, forcing $q = 2$ and $a = \frac{1}{2}$ ($w = 2$); similarly, $w \in \mathbb{Z}$ and $4^{1-a} = \frac{4}{w} \in \mathbb{Z}$ for $w \in (1,4)$ holds uniquely at $w = 2$.
\end{proof}

\subsection{Master Elliptic Perimeter Formula and Explicit Polynomial--Perimeter Hierarchy}

To unify the arc lengths of $\{t_{2^k}(\frac{1}{2}+ib)\}_{k\ge 0}$, let $K(\kappa)$ and $\Pi(\nu, \kappa)$ denote Legendre's complete elliptic integrals of the first and third kinds \cite{ByrdFriedman1971,WhittakerWatson1927},
\[
K(\kappa) := \int_0^{\pi/2}\frac{d\psi}{\sqrt{1-\kappa^2\sin^2\psi}}, \qquad \Pi(\nu, \kappa) := \int_0^{\pi/2}\frac{d\psi}{(1-\nu\sin^2\psi)\sqrt{1-\kappa^2\sin^2\psi}},
\]
and define the $k$-independent prefactor parameter $\nu$ and $k$-th elliptic modulus $\kappa_k \in [0, 1)$ by
\begin{equation}
\label{eq:elliptic_params}
\nu := \frac{4\sqrt{2}}{3 + 2\sqrt{2}} = 12\sqrt{2} - 16 \approx 0.97056, \qquad \kappa_k^2 := \frac{4\sqrt{2}\,k(k - 1)}{\big(k + \sqrt{2}(k - 1)\big)^2} \qquad (k \ge 0).
\end{equation}

\begin{theorem}[Master Elliptic Perimeter Formula and Isometric Twins]
\label{thm:master_perimeter}
For every integer $k \ge 0$, the exact perimeter of $t_{2^k}(\frac{1}{2}+ib)$ over one fundamental period $b \in [0, \frac{2\pi}{\ln 2}]$ is
\begin{equation}
\label{eq:master_perimeter}
\mathcal{L}\!\left(t_{2^k}\!\left(\frac{1}{2}+ib\right)\right) = \frac{4}{2^{k/2}\big|k + \sqrt{2}(k-1)\big|}\Big[k(k-1)\,K(\kappa_k) + (2 - k)(3 - 2\sqrt{2})\,\Pi(\nu, \kappa_k)\Big].
\end{equation}
In particular:
\begin{enumerate}
    \item \textbf{Unique $\Gamma(\frac{1}{4})$ Reduction at $k = 2$:} The third-kind elliptic term $\Pi(\nu, \kappa_k)$ vanishes if and only if $k = 2$ ($t_4$), where Equation \eqref{eq:master_perimeter} reduces via Landen's transformation to $\mathcal{L}(t_4) = 2K(\frac{1}{\sqrt{2}}) = \frac{\Gamma(1/4)^2}{2\sqrt{\pi}}$.
    \item \textbf{Pointwise Arc-Length Isometry of $(t_8, t_{16})$:} For $k = 3$ and $k = 4$, the instantaneous speeds satisfy $\left|\frac{dt_8}{d\theta}\right| \equiv \left|\frac{dt_{16}}{d\theta}\right|$ for all $b \in \mathbb{R}$, with $\kappa_3 = \kappa_4$ and $\mathcal{L}(t_8) = \mathcal{L}(t_{16})$ identically (while $t_8 - t_{16} = -8^{-s}S_2$ traces an origin-centered circle of rational radius $\mathcal{R}_8 = \frac{1}{4}$); moreover, $(t_8, t_{16})$ is the unique non-circular pair with matching elliptic modulus in $\{t_{2^k}\}_{k\ge 0}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Differentiating $t_1(\frac{1}{2}+ib) = (1-\sqrt{2}z)^{-1}$ ($k=0$) and $t_{2^k}(\frac{1}{2}+ib) = -2^{-k/2}z^k(1-\sqrt{2}z)^{-1}$ ($k \ge 1$) with respect to $\theta = b\ln 2$ ($z = e^{-i\theta}$, $\frac{dz}{d\theta} = -iz$) gives
\begin{equation}
\label{eq:velocity_general_k}
\frac{dt_{2^k}}{d\theta} = \frac{\pm i z^k\big(k - (k-1)\sqrt{2}z\big)}{2^{k/2}(1-\sqrt{2}z)^2}, \quad \left|\frac{dt_{2^k}}{d\theta}\right| = \frac{\sqrt{k^2 + 2(k-1)^2 - 2\sqrt{2}\,k(k-1)\cos\theta}}{2^{k/2}(3 - 2\sqrt{2}\cos\theta)},
\end{equation}
with $-$ for $k = 0$ and $+$ for $k \ge 1$. By reflection symmetry $\cos(2\pi - \theta) = \cos\theta$, $\mathcal{L}(t_{2^k}) = 2\int_0^\pi \left|\frac{dt_{2^k}}{d\theta}\right|d\theta$. Substituting $\theta = \pi - 2\psi$ ($\psi \in [0, \frac{\pi}{2}]$, $d\theta = -2\,d\psi$, $\cos\theta = 2\sin^2\psi - 1$) rewrites the denominator as $(3 + 2\sqrt{2})(1 - \nu\sin^2\psi)$ and the radical as $|M_k|\sqrt{1 - \kappa_k^2\sin^2\psi}$, where $M_k := k + \sqrt{2}(k-1)$ (note $\kappa_k^2 = 1 - \frac{(k - \sqrt{2}(k-1))^2}{M_k^2} < 1$ for all $k \in \mathbb{Z}$). Using $(3 + 2\sqrt{2})^{-1} = 3 - 2\sqrt{2}$ and the algebraic split
\[
\frac{\sqrt{1-\kappa_k^2\sin^2\psi}}{1-\nu\sin^2\psi} = \frac{\kappa_k^2/\nu}{\sqrt{1-\kappa_k^2\sin^2\psi}} + \frac{1 - \kappa_k^2/\nu}{(1-\nu\sin^2\psi)\sqrt{1-\kappa_k^2\sin^2\psi}},
\]
together with $\frac{\kappa_k^2}{\nu} = \frac{(3+2\sqrt{2})k(k-1)}{M_k^2}$ and $1 - \frac{\kappa_k^2}{\nu} = \frac{2 - k}{M_k^2}$, integrating over $\psi \in [0, \frac{\pi}{2}]$ yields Equation \eqref{eq:master_perimeter}.

For (1), the coefficient $(2 - k)(3 - 2\sqrt{2})$ of $\Pi(\nu, \kappa_k)$ vanishes if and only if $k = 2$, where $\kappa_2 = \sqrt{\nu} = \frac{2\cdot 2^{-1/4}}{1 + 2^{-1/2}}$ is the ascending Landen transform $\frac{2\sqrt{\kappa_*}}{1+\kappa_*}$ of the self-dual modulus $\kappa_* = \frac{1}{\sqrt{2}}$ \cite{ByrdFriedman1971}. Applying Landen's identity $K(\sqrt{\nu}) = (1 + \frac{1}{\sqrt{2}})K(\frac{1}{\sqrt{2}})$ to \eqref{eq:master_perimeter} at $k = 2$ ($M_2 = 2 + \sqrt{2}$) gives $\mathcal{L}(t_4) = \frac{4\cdot 2}{2(2+\sqrt{2})}(1 + \frac{1}{\sqrt{2}})K(\frac{1}{\sqrt{2}}) = 2K(\frac{1}{\sqrt{2}}) = \frac{\Gamma(1/4)^2}{2\sqrt{\pi}}$.

For (2), dividing Equation \eqref{eq:velocity_general_k} at $k = 4$ by $k = 3$ and factoring $-\sqrt{2}$ from $(4 - 3\sqrt{2}z) = -\sqrt{2}(3z - 2\sqrt{2})$ yields
\[
\frac{dt_{16}/d\theta}{dt_8/d\theta} = \frac{z(4 - 3\sqrt{2}z)}{\sqrt{2}(3 - 2\sqrt{2}z)} = -z\,\frac{3z - 2\sqrt{2}}{3 - 2\sqrt{2}z},
\]
a degree-$2$ finite Blaschke product of unit modulus everywhere on $|z| = 1$ (since $2\sqrt{2}/3 < 1$) \cite{GarciaMashreghiRoss2018}. Hence $\left|\frac{dt_8}{d\theta}\right| \equiv \left|\frac{dt_{16}}{d\theta}\right|$ for all $b \in \mathbb{R}$ and $\mathcal{L}(t_8) = \mathcal{L}(t_{16})$. Finally, for any integers $0 \le k_1 < k_2$, direct subtraction gives
\[
\kappa_{k_1}^2 - \kappa_{k_2}^2 = \frac{-4\sqrt{2}\,(k_1 - k_2)\big((k_1 - 2)(k_2 - 2) - 2\big)}{M_{k_1}^2 M_{k_2}^2},
\]
which vanishes if and only if $(k_1 - 2)(k_2 - 2) = 2$. Because $2$ is prime, the only integer factorizations with $0 \le k_1 < k_2$ are $k_1 - 2 = -2, k_2 - 2 = -1$ ($(k_1, k_2) = (0, 1)$, corresponding to the circles $t_1, t_2$ with $\kappa_0 = \kappa_1 = 0$) and $k_1 - 2 = 1, k_2 - 2 = 2$ ($(k_1, k_2) = (3, 4)$, giving the unique non-circular pair $(t_8, t_{16})$).
\end{proof}

\begin{table}[H]
\centering
\caption{Algebraic and metric invariants of the dyadic curve hierarchy $t_{2^k}(\frac{1}{2}+ib)$ ($k = 0, \dots, 5$), with $W = 2^k(x^2+y^2)$.}
\label{tab:dyadic_hierarchy}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llccc@{}}
\toprule
\textbf{Term ($n = 2^k$)} & \textbf{Polynomial $Q_k(W)$} & \textbf{Nodes / Loops} & \textbf{Signed Area} & \textbf{Perimeter $\mathcal{L}$} \\ \midrule
$t_1$ ($k = 0$) & $1 - W$ \emph{($2x = 1 - W$)} & $0 \,/\, 1$ & $+2\pi$ & $8.88577$ \\
$t_2$ ($k = 1$) & $W + 1$ & $0 \,/\, 1$ & $+\frac{\pi}{2}$ & $4.44288$ \\
\textbf{$t_4$ ($k = 2$)} & \textbf{$W^2 + 4W - 1$} & \textbf{$1 \,/\, 2$} & \textbf{$0$} & \textbf{$3.70815$} \\
$t_8$ ($k = 3$) & $W^3 + 9W^2 - 7W + 1$ & $2 \,/\, 3$ & $-\frac{\pi}{8}$ & $3.57602$ \\
$t_{16}$ ($k = 4$) & $W^4 + 18W^3 - 28W^2 + 10W - 1$ & $2 \,/\, 3$ & $-\frac{\pi}{8}$ & $3.57602$ \\
$t_{32}$ ($k = 5$) & $W^5 + 35W^4 - 88W^3 + 56W^2 - 13W + 1$ & $3 \,/\, 4$ & $-\frac{3\pi}{32}$ & $3.39999$ \\ \bottomrule
\end{tabular}
\end{table}

Evaluating Theorem \ref{thm:poly_tower}, Corollary \ref{cor:signed_area}, Proposition \ref{prop:circle_area}, and Theorem \ref{thm:master_perimeter} explicitly for $k = 0, \dots, 5$ (Table \ref{tab:dyadic_hierarchy}, with $r^2 = x^2 + y^2$ and $\nu = 12\sqrt{2} - 16$) pairs each primitive integer Cartesian equation with its exact closed-form perimeter:
\begin{itemize}
    \item \textbf{$k = 0, 1$ ($t_1$ and $t_2$, Unicircular Circles):} Here $k(k-1) = 0$ and $\kappa_0 = \kappa_1 = 0$. Since $(3 - 2\sqrt{2})\Pi(\nu, 0) = \frac{\pi}{2}$, the circles $r^2 + 2x - 1 = 0$ ($t_1$) and $2r^2 - 4x + 1 = 0$ ($t_2$) have circumferences $\mathcal{L}(t_1) = 2\pi\sqrt{2} \approx 8.88577$ and $\mathcal{L}(t_2) = \pi\sqrt{2} \approx 4.44288$.
    \item \textbf{$k = 2$ ($t_4$, Bicircular Quartic / Bernoulli Lemniscate):} With $W = 4r^2$, $Q_2(W) = W^2 + 4W - 1$ expands to $16r^4 + (16 - 32x)r^2 - 1 = 0$. Since $2 - k = 0$ eliminates $\Pi(\nu, \kappa_2)$ and leaves $\kappa_2^2 = \nu$,
    \[
    \mathcal{L}(t_4) = (4 - 2\sqrt{2})\,K\!\left(\sqrt{12\sqrt{2}-16}\right) = 2\,K\!\left(\frac{1}{\sqrt{2}}\right) = \frac{\Gamma(1/4)^2}{2\sqrt{\pi}} \approx 3.70815.
    \]
    \item \textbf{$k = 3$ ($t_8$, Tricircular Sextic):} With $W = 8r^2$, $Q_3(W) = W^3 + 9W^2 - 7W + 1$ yields the integer sextic $512r^6 + (576 - 1024x)r^4 - 56r^2 + 1 = 0$, with modulus $\kappa_3 = \sqrt{408\sqrt{2} - 576} \approx 0.99957$ and perimeter
    \[
    \mathcal{L}(t_8) = (18\sqrt{2} - 24)\,K(\kappa_3) + (24 - 17\sqrt{2})\,\Pi(\nu, \kappa_3) \approx 3.57602.
    \]
    \item \textbf{$k = 4$ ($t_{16}$, Tetracircular Octic --- Isometric Twin of $t_8$):} With $W = 16r^2$, $Q_4(W) = W^4 + 18W^3 - 28W^2 + 10W - 1$ yields $65536r^8 + (73728 - 131072x)r^6 - 7168r^4 + 160r^2 - 1 = 0$. Despite being degree $8$ with half-scale modulus $|t_{16}| = \frac{1}{\sqrt{2}}|t_8|$, $\kappa_4 = \kappa_3 = \sqrt{408\sqrt{2} - 576}$ and its perimeter matches $\mathcal{L}(t_8)$ identically:
    \[
    \mathcal{L}(t_{16}) = (18\sqrt{2} - 24)\,K(\kappa_3) + (24 - 17\sqrt{2})\,\Pi(\nu, \kappa_3) = \mathcal{L}(t_8) \approx 3.57602.
    \]
    \item \textbf{$k = 5$ ($t_{32}$, Pentacircular Decic):} With $W = 32r^2$, $Q_5(W) = W^5 + 35W^4 - 88W^3 + 56W^2 - 13W + 1$ yields $33554432r^{10} + (36700160 - 67108864x)r^8 - 2883584r^6 + 57344r^4 - 416r^2 + 1 = 0$, with $\kappa_5 = \sqrt{\frac{4560\sqrt{2} - 6400}{49}} \approx 0.99810$ and perimeter
    \[
    \mathcal{L}(t_{32}) = \frac{80 - 50\sqrt{2}}{7}\,K(\kappa_5) + \frac{93\sqrt{2} - 132}{14}\,\Pi(\nu, \kappa_5) \approx 3.39999.
    \]
\end{itemize}

\section{Conclusion}

By distributing the Euler prefactor $(1 - 2^{1-s})^{-1}$ across the terms of the Dirichlet eta series, we have shown that the critical line $a = \frac{1}{2}$ is characterized simultaneously by three independent geometric and arithmetic properties: it is the unique abscissa where the base-$2$ M\"obius circle $S_2(s)$ and all its odd-even dyadic descendants $P_m(s)$ are centered at the origin $(0,0)$, the unique abscissa where the multiples-of-$4$ anchor $t_4(a+ib)$ traces a Lemniscate of Bernoulli, and the unique rational abscissa in $(0,1)$ where every dyadic curve $t_{2^k}(a+ib)$ ($k \ge 1$) is defined by an irreducible algebraic equation with rational (and integer) Cartesian coefficients. Furthermore, pairing odd indices by addition ($P_m = t_m + t_{2m}$) and even indices by forward subtraction ($t_{2j} - t_{4j}$, including $D_{4m}$) unites all terms into $\sum_{n=1}^\infty q_n(s) = (1 - 2^{-s})\zeta(s) = 1 + W(s)$, telescoping the paired pure-power-of-$2$ circles identically to $(+1, 0)$ for all $a > 0$ ($a \neq 1$) so that varying $a$ leaves the zero-cancellation target $(-1, 0)$ motionless while unraveling the remaining concentric circles $q_n(\frac{1}{2}+ib)$ ($n \neq 2^k$) into off-center rosettes for $a \neq \frac{1}{2}$; conversely, inverting the pure-power differences generates the dyadic curve tower sequentially via phase-locked epicyclic circle addition $t_{2^{k+1}} = t_{2^k} + \mathcal{C}_{2^k}$ and equates each curve's signed area to the winding area $(1-k)\pi\mathcal{R}_{2^k}^2$ of its generating circle increment. Finally, linking Euler's Beta--Gamma and elliptic integral framework \cite{Euler1730,Euler1749,Euler1761,Euler1772} to the Chebyshev polynomial recurrence $Q_{k+1}(W) = (3W-1)Q_k(W) - 2W^2 Q_{k-1}(W)$ establishes the zero-sum signed-area law $\mathcal{A}_{\mathrm{signed}}(t_{2^k}) = \frac{2-k}{2^k}\pi$ and a unified complete elliptic perimeter formula across $\{t_{2^k}\}_{k\ge 0}$, singling out $t_4(\frac{1}{2}+ib)$ as the unique zero-area curve whose perimeter reduces to $\frac{\Gamma(1/4)^2}{2\sqrt{\pi}}$ and $(t_8, t_{16})$ as a unique non-circular pointwise arc-length isometric pair on the critical line.

\section*{Acknowledgments}

The author gratefully acknowledges \url{https://tacoyaci.github.io/} for her informal notes and helpful feedback on an earlier version of this manuscript, and thanks Andreas Holmstrom of PeakMath for his encouragement and kind words.

\end{document}